\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem,xcolor,graphicx,tikz}
\definecolor{inkblue}{HTML}{2B5A8C}
\definecolor{inkgreen}{HTML}{185D59}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\setlist[itemize]{leftmargin=1.55em,itemsep=2pt,topsep=4pt}
\setlist[enumerate]{leftmargin=1.85em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\crefname{figure}{Figure}{Figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\newcommand{\OPT}{\mathrm{OPT}}

\hypersetup{pdfauthor={Arindam Khan and Yashaswini Mathur},pdftitle={A PTAS for Weighted Vertex Cover and a Subgraph Hitting Dichotomy on String Graphs}}
\begin{document}
\title{A PTAS for Weighted Vertex Cover and a\\ Subgraph Hitting Dichotomy on String Graphs}
\author{Arindam Khan\thanks{Indian Institute of Science, Bengaluru, India. \texttt{arindamkhan@iisc.ac.in}} \and Yashaswini Mathur\thanks{Indian Institute of Science, Bengaluru, India. \texttt{yashaswinim1@iisc.ac.in}}}
\date{}
\maketitle

\begin{abstract}
We give a deterministic polynomial-time approximation scheme (PTAS)
for minimum-weight vertex cover on every graph class excluding a
fixed induced minor, for arbitrary nonnegative rational weights.
In particular, our algorithm applies to string graphs without
requiring a geometric representation. Previously, the best known
polynomial-time approximation ratios on string graphs were $11/6$
for unit weights with a representation and $1.9999$ for arbitrary
weights. For graphs excluding a fixed induced minor, the best known
approximation scheme required quasipolynomial time.

More generally, we establish an approximation dichotomy for
\emph{minimum-weight $\mathcal F$-subgraph hitting} on string graphs.
Given a graph $G$ and a fixed finite family $\mathcal F$ of graphs,
the goal is to find a minimum-weight vertex set $Z$ such that $G-Z$
contains no member of $\mathcal F$ as a subgraph.
If $\mathcal F$ contains a bipartite graph, we give a PTAS on every
graph class excluding a fixed induced minor. If every member of
$\mathcal F$ is nonbipartite, the problem is APX-complete even with
unit weights, already on segment graphs and on intersection graphs
of axis-parallel rectangles.

Our main algorithmic ingredient is a new decomposition technique.
For every fixed $\varepsilon>0$, we construct a polynomial-size
search tree for the input $n$-vertex graph. Each selection in the
tree yields disjoint groups of $O(\log n)$ vertices with no edges
between distinct groups. For every independent set, some selection
retains all but at most $\varepsilon n$ of its vertices.
We extend this construction to sparse induced subgraphs and use
it recursively for subgraph hitting.
\end{abstract}

\section{Introduction}\label{km:sec1}
Vertex cover is a fundamental problem in combinatorial optimization
and one of Karp's 21 NP-complete problems~\cite{Karp72}.
A \emph{vertex cover} of a graph $G$ is a set of vertices meeting
every edge. Its complement is an \emph{independent set}, a set of
pairwise nonadjacent vertices. We write $G-Z$ for the graph left
after deleting a set $Z$ of vertices. We seek a vertex cover of
minimum size.  Under the Unique Games Conjecture, 2-approximation is 
optimal for the problem~\cite{KR08}.

However, several graph classes admit better approximations. On bipartite graphs,
whose vertices split into two independent sets, a minimum cut gives
an exact polynomial-time algorithm. On planar graphs, Baker's
technique~\cite{Baker94} gives a \emph{polynomial-time approximation
scheme} (PTAS). For every fixed $\varepsilon>0$, such a scheme runs
in polynomial time and returns a solution of cost at most
$(1+\varepsilon)$ times the optimum.

In a geometric setting the vertices represent objects and the edges
represent intersections. A vertex cover then specifies which objects
to remove to make the others pairwise disjoint. The
\emph{intersection graph} of a family of sets has one vertex per
set, with two vertices adjacent exactly when their sets intersect.
Line segments in the plane give \emph{segment graphs}. Allowing
arbitrary plane curves, each a continuous image of the unit interval,
gives \emph{string graphs}. A family of curves realizing the graph
is a \emph{representation}. String graphs also include intersection
graphs of disks and of axis-parallel rectangles. In each object one
can draw a curve visiting a chosen common point for every pairwise
intersection involving that object.

We study \emph{minimum-weight vertex cover} on finite,
simple and undirected graphs. Each vertex $v$ has a nonnegative rational
weight $w_v$, and the cost of a set $Z$ is $w(Z)=\sum_{v\in Z}w_v$.
The usual linear programming relaxation gives a factor of two for
arbitrary weights~\cite{NT75}. For disks, a PTAS is known for unit
weights even without a representation~\cite{LPSXZ23}. For
axis-parallel rectangles, Bar-Yehuda, Hermelin and Rawitz~\cite{BHR11}
gave a $(3/2+\varepsilon)$-approximation for arbitrary weights.

For string graphs, Lokshtanov et al.~\cite{LPSXZ24} proposed a
randomized $1.9999$-approximation. Bonnet and
Rz\k{a}\.zewski~\cite{BR25} identified a gap in the decomposition
on which the proof relied. For unit weights they gave an
$11/6$-approximation when the curves are supplied. Without the
curves they could distinguish instances of optimum at most $k$
from those of optimum greater than $11k/6$.

An \emph{induced minor} is obtained by deleting vertices and
contracting edges, suppressing loops and parallel edges. An ordinary
minor also allows edge deletions. String graphs exclude as an
induced minor the graph obtained by subdividing every edge of the
complete graph $K_5$ once. Bonnet and Rz\k{a}\.zewski~\cite[p.~24:5]{BR25}
asked whether one can construct a cover within a constant factor
strictly below two on string graphs given without a representation
and on graphs excluding a fixed induced minor. Davies et al.~\cite[Section~8]{DRSW26} subsequently supplied the decomposition
needed for the $1.9999$ guarantee on string graphs. 

A vertex cover meets every copy of the single edge $K_2$. More generally, fix a
nonempty finite family $\mathcal F$ of graphs, each with at least
one vertex. We call its members \emph{patterns}. A \emph{copy} of
$F$ in $G$ is an injection from $V(F)$ to $V(G)$ preserving edges.
Extra edges are allowed, even between images of different components.
In \emph{minimum-weight $\mathcal F$-subgraph hitting}, we seek a
minimum-weight set $Z$ such that $G-Z$ contains no copy of any
$F\in\mathcal F$. For instance, taking $\mathcal F=\{K_3\}$ asks
us to eliminate all triples of pairwise intersecting curves.

What determines whether this problem admits a PTAS? The complete
bipartite graph $K_{b,b}$ has two independent sides of size $b$
and all edges between them. Every bipartite graph on at most $b$
vertices embeds in $K_{b,b}$. Thus if $\mathcal F$ contains even
one bipartite pattern, every feasible remainder excludes some fixed
$K_{b,b}$ as a subgraph. Otherwise every bipartite graph is a feasible
remainder. In the former case Dvo\v{r}\'ak et al.~\cite[Theorem~1.7]{DLPSXZ23}
gave a $(2+\varepsilon)$-approximation on string graphs with unit
weights. Can we show that the same distinction determines the
approximability of the weighted problem?

\subsection{Our results}\label{km:sec1-2}
We resolve the above questions affirmatively. 
First, we provide PTAS for weighted vertex cover on string graphs.
\begin{theorem}[Weighted vertex cover]\label{km:the11}
For every fixed graph $H$, minimum-weight vertex cover admits a PTAS
on graphs excluding $H$ as an induced minor. In particular, it admits
a PTAS on string graphs without a representation.
\end{theorem}

Then we show a dichotomy for subgraph hitting. 
\footnote{APX consists of the NP optimization problems admitting
a polynomial-time constant-factor approximation. An APX-complete
problem belongs to APX and every problem in APX reduces to it by a
reduction preserving approximation schemes. The latter property is
APX-hardness and rules out a PTAS unless $\mathsf P=\mathsf{NP}$.}

\begin{samepage}
\begin{theorem}[Subgraph hitting dichotomy]\label{km:the14}
Let $\mathcal F$ be a fixed nonempty finite family of graphs, each
with at least one vertex. On string graphs, minimum-weight
$\mathcal F$-subgraph hitting admits a PTAS if $\mathcal F$ contains
a bipartite graph and is APX-complete otherwise. More precisely,
\begin{enumerate}[label=(\roman*)]
\item If $\mathcal F$ contains a bipartite graph, the problem admits
a PTAS on graphs excluding any fixed $H$ as an induced minor.
\item If every member of $\mathcal F$ is nonbipartite, the problem is
APX-complete with unit weights even on segment graphs and on
intersection graphs of axis-parallel rectangles, with a representation
supplied in either case.
\end{enumerate}
\end{theorem}
\end{samepage}

The dichotomy holds separately for segments and for axis-parallel
rectangles and includes disconnected patterns. For instance, a
\emph{matching} is a set of pairwise vertex-disjoint edges. Hitting
every matching of size $k+1$ leaves a graph in which every matching
has size at most $k$.

Put $q=\max_{F\in\mathcal F}|V(F)|$. On arbitrary graphs a simple
linear program gives a $q$-approximation. Minimize $\sum_v w_v x_v$
over $x\ge0$ subject to $\sum_{v\in C}x_v\ge1$ for the vertex set
$C$ of each forbidden copy. There are polynomially many constraints
since $q$ is fixed. Every copy contains a vertex with $x_v\ge1/q$.
Taking all such vertices costs at most $q$ times the fractional
optimum. This proves membership in APX in part~(ii).

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llll@{}}
\toprule
Problem and input class & Weights & Previous guarantee & This work\\
\midrule
Vertex cover, rectangles & arbitrary & $3/2+\varepsilon$~\cite{BHR11} & PTAS\\
Vertex cover, strings & unit & $11/6$~\cite{BR25} & PTAS\\
Vertex cover, strings & arbitrary & $1.9999$~\cite{LPSXZ24,DRSW26} & PTAS\\
Vertex cover, $H$-induced-minor-free & arbitrary & $2$~\cite{NT75}, QPTAS~\cite{BC26,HP23} & PTAS\\
$\mathcal F$-hitting, strings & unit & $2+\varepsilon$~\cite{DLPSXZ23} & PTAS\\
$\mathcal F$-hitting, $H$-induced-minor-free & arbitrary & $q$ (LP rounding) & PTAS\\
\bottomrule
\end{tabular}
\caption{Guarantees for constructing a solution. In the last two rows
$\mathcal F$ contains a bipartite graph and $q$ is the maximum number of vertices in a pattern.
QPTAS denotes a quasipolynomial-time
approximation scheme.}
\label{km:tab1}
\end{table}

\subsection{Our techniques}\label{km:sec1-5}

A natural strategy for vertex cover is to delete a small set of vertices,
solve the remaining components separately and add the deleted vertices
to the cover. A \emph{balanced separator} is a set of vertices whose removal
leaves each component with at most two thirds of the vertices. For graphs in our classes
with $m$ edges and at least two vertices, a separator of size
$O_H(\sqrt m)$ suffices~\cite{DRSW26}. But the grid of $r$ horizontal
and $r$ vertical segments gives $K_{r,r}$, where every balanced
separator has at least $2r/3$ vertices. Yet every independent set
lies entirely on one side of the grid. If we offer a choice of which
side to delete, one choice preserves the whole set.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=.68cm,y=.62cm]
\foreach \i in {0,...,3}{
 \draw[inkgreen,very thick] (-.38,\i)--(3.38,\i);
 \draw[inkblue,very thick] (\i,-.38)--(\i,3.38);
}
\foreach \i in {0,...,3}{
 \foreach \j in {0,...,3}{\draw[black!45] (6,\i)--(9,\j);}
}
\foreach \i in {0,...,3}{
 \fill[inkgreen] (6,\i) circle (2.2pt);
 \fill[inkblue] (9,\i) circle (2.2pt);
}
\draw[->,thick] (3.9,1.5)--(5.25,1.5);
\node[draw=inkblue,rounded corners,inner sep=4pt] (root) at (12,1.5) {$K_{4,4}$};
\foreach \i in {0,...,3}{
 \fill[inkblue] (15.1+.8*\i,2.55) circle (2.2pt);
 \fill[inkgreen] (15.1+.8*\i,.45) circle (2.2pt);
}
\draw[->] (root.east)--(14.65,2.55);
\draw[->] (root.east)--(14.65,.45);
\node at (16.3,3.15){keep vertical};
\node at (16.3,-.15){keep horizontal};
\end{tikzpicture}
\caption{A grid and its intersection graph. Any balanced separator
of $K_{4,4}$ removes at least three vertices. Keeping either side gives four
singleton groups, and every independent set survives one of the choices.}
\label{fig:grid}
\end{figure}

A graph is \emph{$d$-degenerate} if every nonempty induced subgraph
has a vertex of degree at most $d$. Thus an independent set induces
a $0$-degenerate graph. Our main algorithmic tool is
the following more general guarantee. Fix $d$ and $\eta>0$. Given
an $n$-vertex graph in our class we build a polynomial-size tree
whose nodes either offer a choice of subproblems or split a problem
into independent subproblems. Starting at the root, a \emph{selection}
takes one child at each choice and all children at each split. Its leaves give
pairwise disjoint groups of $O(\log n)$ vertices with no edge
between distinct groups. For every $S$ inducing a $d$-degenerate
graph, some selection leaves at most $\eta n$ vertices of $S$
outside the groups. There may be exponentially many selections.
For independent set, we optimize over all of them by exhaustive
search within groups, addition at splits and maximization at choices.

At a subproblem with $s$ vertices set a degree threshold $t$ proportional
to $s/\log n$. If fewer than $t$ vertices have degree at least $t$,
remove them and a balanced separator of the rest. The immediate
estimate $O(s/\sqrt{\log n})$ per separator is too large over
$\Theta(\log n)$ levels. Charging each edge at the last call where
it appears gives $\sum_x m_x/s_x=O(n/\log n)$, where $m_x$ counts
edges just before separation in a call of size $s_x$. Since
$\sum_x s_x=O(n\log n)$, Cauchy--Schwarz bounds the total separator
size by an arbitrarily small fraction of $n$ for a suitable threshold.

Otherwise we branch. If a high-degree vertex $v$ belongs to an
independent set $S$, we can discard its neighbors. If none does,
we can discard all high-degree vertices. But naming $v$ may cost $\log n$ bits,
our budget up to a constant along an entire path. We instead group
columns of the neighborhood matrix by frequency to obtain a list
of sets $Q$ to discard. An option costing $b$ bits removes
$\Omega(bt)$ vertices, and some option has $|Q\cap S|\le\eta|Q|$.
Charging each choice to all surviving vertices bounds the loss
when the budget runs out.

For weighted vertex cover we replace each vertex by pairwise
nonadjacent copies in proportion to its rounded weight. We choose
the rounding precision and the search accuracy so that together
they cost at most an $\eta$ fraction of the total weight. A reduction
of Nemhauser and Trotter~\cite{NT75} lets us assume that this weight
is at most twice the optimum, which gives the desired relative error.

For subgraph hitting, an error proportional to the total weight
can be too large. Hitting a triangle with vertex weights $1,W,W$
costs just one for every $W\ge1$. We process the vertices in order
of decreasing weight. On each prefix we start with a feasible deletion
of weight $\omega$ at most three times the optimum for that prefix.
We use this budget even after rounding some fractional decisions,
when the remaining optimum may be much smaller.

We confine the additive error to a set of \emph{anchors} of weight
$O_\varepsilon(\omega)$ containing a feasible deletion. Every
forbidden copy thus has at most $q-1$ vertices outside the anchors.
If a forbidden pattern is bipartite, the graph outside the anchors
excludes some fixed complete bipartite graph. This gives us a
sparse graph whose vertices we can order to control short paths.

We divide the nonanchors into \emph{active} vertices, whose deletion
we decide individually, and \emph{private} vertices. We cover all
private vertices by overlapping sets called \emph{cells}, which can
also contain active vertices. Within each cell we solve smaller
hitting problems recursively, since we need only describe pieces
on at most $q-1$ vertices. Overlap creates two difficulties. We may
pay several times for deleting the same vertex, and we may use it
twice in a purported copy. We bound the cost by averaging over a
constant number of covers. To prevent repeated use, we color the
nonanchors and test one set of at most $q$ colors at a time. Within
each test the pieces assigned to different cells are disjoint and
have no edges between them.

The search must also retain decisions shared by several subproblems.
We \emph{promote} a vertex when we reserve its decision for all descendants.
At each split the children have disjoint vertex sets but inherit the
same $O(\log n)$ promoted vertices. There are
$2^{\Theta(\log n\log\log n)}$ ways to partition that many vertices
according to connectivity. A second coloring reduces the connections
we need to preserve to paths of bounded length. We show that a graph
with only $O(\log n)$ edges suffices to describe all the required
partitions by taking subsets of its edges.

For hardness, start with vertex cover on cubic graphs, in which
every vertex has degree three. Subdivide each edge twice and draw
the resulting graph with segments or rectangles, allowing extra
intersections. If the forbidden pattern is a triangle, complete each
intended intersection to a triangle with one new object. Deleting a
cover of the subdivided graph leaves a bipartite graph, even with the
extra intersections. For a general connected nonbipartite pattern,
one must prevent pieces of several attachments from forming a new
copy. We choose the part to attach at each intersection by comparing
the sizes and mutual distances of the maximal nonbipartite subgraphs
that remain connected after deletion of any one vertex.

\subsection{Related work}\label{km:sec1-1}

The framework of Lokshtanov et al.~\cite{LPSXZ23} for disk graphs
extends beyond vertex cover to several other unweighted deletion
problems. Dvo\v{r}\'ak et al.~\cite{DLPSXZ23}
obtained schemes for unweighted subgraph hitting on intersection graphs
of pseudo-disks, planar regions whose boundaries meet pairwise at most
twice.

Bonnet and Chang~\cite{BC26} gave a quasipolynomial-time approximation
scheme for maximum-weight independent set on graphs excluding a fixed
induced minor. Its running time is $n^{(\log n)^{O(1)}}$ for fixed
accuracy. By the reduction of Har-Peled~\cite{HP23}, this also gives
a quasipolynomial-time scheme for weighted vertex cover. Our
polynomial-time algorithm for independent set has additive error,
which can exceed the optimum when the latter is small compared with
the total weight.

Lokshtanov et al.~\cite{LPSXZ26} obtained quasipolynomial-time
schemes for a range of unweighted deletion problems on the same
graph classes, including vertex cover and deletion to a forest.
We use their method for counting pairs of vertices to preserve
short connections. Our construction of a common vertex
order for several sparse graphs builds on Siebertz~\cite{Sie26}.

\subsection{Organization}\label{km:sec1-7}

Sections~\ref{km:sec2} and~\ref{km:sec3} develop the structural
properties and the search tree. Appendix~\ref{km:appA} gives the
construction for dense graphs. Section~\ref{km:sec4} proves
\cref{km:the11} and gives a general method for converting
additive error into relative error. Sections~\ref{vd:sec3} and~\ref{wh:orders}
show how to preserve short connections and construct a common
vertex order, respectively. Section~\ref{sec:wh} proves
\cref{km:the14}(i). The hardness proof in Section~\ref{km:sec7}
is independent of the algorithms. Section~\ref{sec:open} presents
three open problems.

\section{Structural properties of the input graphs}\label{km:sec2}

Two operations recur in the algorithms. To encode a weight we
replace a vertex by pairwise nonadjacent copies. To encode an
interaction we represent a connected set by a single vertex, even
when the sets overlap. We work in a graph class closed under both
operations, so that the same separator and neighborhood bounds
apply throughout.

\subsection{Induced minors}\label{km:sec2-1}

For $X \subseteq V(G)$, let $G[X]$ be the subgraph induced by $X$ and write $G-X =
G[V(G)\setminus X]$. We denote the open neighborhood of $v$ by $N_{G}(v)$ and the
vertices outside $X$ with a neighbor in $X$ by $N_{G}(X)$. Two sets \emph{touch} if
they intersect or an edge joins them. Otherwise they are \emph{anticomplete}.

A \emph{model} of $J$ in $G$ consists of pairwise disjoint nonempty connected sets
$(X_{j})_{j\in V(J)}$, called \emph{branch sets}, such that $X_{i}$ and $X_{j}$ touch
whenever $ij \in E(J)$. In an \emph{induced model} they touch exactly when $ij \in
E(J)$, for distinct $i,j$. Contracting each branch set after deleting all other
vertices gives $J$ in the induced case. In the ordinary case we may also need to
delete edges. Conversely, tracing the contractions back gives a model of the
corresponding kind. Taking induced minors is transitive.

Write $K_\ell$ for the complete graph on $\ell$ vertices and $\mathrm{sub}(J)$ for the graph obtained by subdividing each edge of $J$ once.
Its \emph{original vertices} are those of $J$, and the \emph{subdivision vertex} of
$ij$ is adjacent just to $i$ and $j$. For an integer $\ell \ge 5$ put
\[
\mathcal C_\ell=\{G:\ \mathrm{sub}(K_\ell)\text{ is not an induced minor of}G\}.
\]

Every graph $J$ with at most $\ell$ vertices is an induced minor of
$\mathrm{sub}(K_\ell)$. Keep the original vertices representing $V(J)$ and just the
subdivision vertices representing $E(J)$. Contract one incident edge
 of each retained subdivision vertex. It follows that every graph excluding $H$ as an
induced minor belongs to $\mathcal{C}_{\ell}$ for $\ell=\max\{5,|V(H)|\}$. We fix this
$\ell$ and prove the approximation results for $\mathcal{C}_{\ell}$.

\subsection{Touching graphs and independent expansions}\label{km:sec2-2}

The \emph{touching graph} of a family $(X_{i})_{i\in I}$ of nonempty connected vertex
sets of $G$ has vertex set $I$. Distinct indices $i,j$ are adjacent precisely when
$X_{i}$ and $X_{j}$ touch. Repetitions are allowed. The next lemma shows why we
excluded a subdivided clique. In a putative model we can remove overlaps by shortening
the paths that represent its subdivided edges.

\begin{lemma}[Touching graphs]\label[lemma]{km:lem21}
Every touching graph of nonempty connected vertex sets of a graph in
$\mathcal{C}_{\ell}$ belongs to $\mathcal{C}_{\ell}$.
\end{lemma}

\begin{proof}
Suppose the touching graph contains an induced model $(M_{p})_{p}$ of
$\mathrm{sub}(K_\ell)$. For each $p$ put $Y_{p} = \bigcup_{i\in M_{p}} X_{i}$. The
connectivity of $M_{p}$ implies that $Y_{p}$ is connected in $G$. For distinct indices
$p,p'$, the sets $Y_{p},Y_{p'}$ touch exactly when $pp'$ is an edge of
$\mathrm{sub}(K_\ell)$. The only obstacle to using the $Y_{p}$ as branch sets is that
two touching sets may intersect.

Write $A_{i}$ for the set of original vertex $i$ and $B_{ij}$ for that of the
subdivision vertex of $ij$. The $A_{i}$ are pairwise anticomplete, as are the
$B_{ij}$. Moreover, $B_{ij}$ touches just $A_{i}$ and $A_{j}$ among the original sets.
Take a shortest path from $A_{i}$ to $A_{j}$ in $G[A_{i} \cup B_{ij} \cup A_{j}]$ and
let $C_{ij}$ be its set of internal vertices. Since $A_{i}$ and $A_{j}$ are
anticomplete, $C_{ij}$ is nonempty. By minimality it lies in $B_{ij} \setminus
(A_{i}\cup A_{j})$. It is connected and has a neighbor in each of $A_{i},A_{j}$.
Shrinking every $B_{ij}$ in this way preserves all required nonadjacencies. Thus the
$A_{i}$ and $C_{ij}$ form an induced model of $\mathrm{sub}(K_\ell)$ in $G$.
\end{proof}

By transitivity, $\mathcal C_\ell$ is also closed under induced minors,
in particular under induced subgraphs.

An \emph{independent expansion} replaces each vertex $v$ by $k_{v} \ge 0$ pairwise
nonadjacent copies. All copies of $u$ are joined to all copies of $v$ when $uv \in
E(G)$, and there are no other edges.

\begin{lemma}[Independent expansions]\label[lemma]{km:lem23}
Every independent expansion of a graph in $\mathcal{C}_{\ell}$ belongs to $\mathcal{C}_{\ell}$.
\end{lemma}

\begin{proof}
Let $(M_{p})_{p}$ be an induced model of $\mathrm{sub}(K_\ell)$ in an expansion $G'$
of $G$. Project each $M_{p}$ onto its set $Y_{p}$ of original vertices of $G$. Each
$Y_{p}$ is connected, and adjacent branch sets project to touching sets. For
nonadjacent $p,p'$, no edge joins $Y_{p}$ to $Y_{p'}$. We must check that these two
projections are disjoint.

Suppose $M_{p}$ and $M_{p'}$ contain copies $v',v''$ of the same vertex. The copies
have identical neighborhoods. If $M_{p}$ contained a second vertex, $v'$ would have a
neighbor in $M_{p}$ by connectivity, and that neighbor would also be adjacent to
$v''$. Thus $M_{p} = \{v'\}$ and symmetrically $M_{p'} = \{v''\}$. This would give $p$
and $p'$ identical neighborhoods in $\mathrm{sub}(K_\ell)$. But original vertices have
distinct sets of $\ell - 1$ neighbors, and subdivision vertices have distinct pairs of
neighbors. Hence the touching graph of the $Y_{p}$ is $\mathrm{sub}(K_\ell)$, so $G
\notin \mathcal{C}_{\ell}$ by \cref{km:lem21}.
\end{proof}

\begin{lemma}[String graphs]\label[lemma]{km:lem24}
Every string graph belongs to $\mathcal{C}_{5}$ and hence to $\mathcal{C}_{\ell}$.
\end{lemma}

\begin{proof}
Every minor of a planar graph is planar, whereas $K_5$ is
nonplanar. Thus every planar graph lies in $\mathcal C_5$, since
a model of $\mathrm{sub}(K_5)$ would give a $K_5$ minor. By \cref{km:lem21}, it suffices to realize the string graph as
the touching graph of connected sets in a planar graph.

Take a representation by compact plane curves. Since the family is finite, we can
choose connected open neighborhoods of the curves so that disjoint curves have
disjoint neighborhoods. For each intersecting pair mark a common point. Inside the
neighborhood of each curve draw a polygonal walk through its marked points, using a
single point if necessary. Such walks exist since connected open subsets of the plane
are polygonally connected. Two walks meet exactly when their curves do.

Make the union of the walks into a plane graph by placing vertices at all endpoints,
bends, crossings, isolated points, and ends of overlaps. Subdivide each edge once.
Each walk now gives a connected vertex set. If two such sets are joined by an edge,
one contains its subdivision vertex, hence both ends of the original edge. Thus two
sets touch exactly when the walks meet. Finally, $\mathrm{sub}(K_5)$ is an induced
subgraph of $\mathrm{sub}(K_\ell)$, so $\mathcal{C}_{5} \subseteq \mathcal{C}_{\ell}$.
\end{proof}

\subsection{Separators and neighborhood traces}\label{km:sec2-4}

A balanced separator leaves no component with more than two thirds
of the original vertices. We use the following algorithmic bound.

\begin{lemma}[{Balanced separators~\cite[Theorem~5.2]{DRSW26}}]\label[lemma]{km:the28}
For fixed $\ell$, a deterministic polynomial-time algorithm finds in every graph in
$\mathcal{C}_{\ell}$ with $s \ge 2$ vertices and $m$ edges a set of at most
$c_{\mathrm{sep}}\sqrt m$ vertices whose removal leaves components of size at most
$2s/3$. The constant $c_{\mathrm{sep}} \ge 1$ depends only on $\ell$.
\end{lemma}

Fix an integer $c_{\mathrm{sep}}$ as in \cref{km:the28}.
In a dense graph the separator may be large. Instead we count
neighborhoods after excluding large complete subgraphs.

The \emph{trace} of a vertex $v$ on $X$ is $N_{G}(v) \cap X$. A set $X$ is
\emph{shattered} if each subset of $X$ is a trace. A \emph{clique} is a set of
pairwise adjacent vertices. A graph is $K_k$-free if it has no clique of size $k$.

\begin{lemma}[Few traces]\label[lemma]{km:lem211}
For every integer $k \ge 2$ there is a constant $c_{\mathrm{vc}} \ge 1$, depending
only on $\ell$ and $k$, such that in every $K_{k}$-free graph $G \in
\mathcal{C}_{\ell}$ the vertices of $G$ have at most $(|X| + 1)^{c_{\mathrm{vc}}}$
distinct traces on every set $X \subseteq V(G)$.
\end{lemma}

\begin{proof}
A split graph is one whose vertices can be partitioned into a clique
and an independent set. By Nguyen, Scott and Seymour~\cite[Lemma~5.1]{NSS25},
a class closed under induced subgraphs has bounded shattered set
size if it excludes, as induced subgraphs, a bipartite graph, the
complement of a bipartite graph and a split graph. In our class
$\mathrm{sub}(K_\ell)$ serves as the first exclusion and $K_k$ as
both of the others. Write $c_{\mathrm{vc}}\ge1$ for an integer bound
on the size of a shattered set. By the Sauer--Shelah lemma~\cite{Sau72}
the number of traces on $X$ is at most
$\sum_{i=0}^{c_{\mathrm{vc}}}\binom{|X|}{i} \le (|X| + 1)^{c_{\mathrm{vc}}}$.
\end{proof}

We will also use the following elementary consequence of degeneracy.
An \emph{orientation} directs each edge toward one of its endpoints.
The \emph{outdegree} $\deg^+(v)$ counts the edges directed away from $v$.
In a $d$-degenerate graph, repeatedly remove a vertex of degree at
most $d$ and direct its incident edges toward the remaining vertices.
Every vertex then has at most $d$ outgoing edges.

\section{A search tree for sparse induced subgraphs}\label{km:sec3}

How can we break a graph into small components while retaining
almost all of an unknown independent set? On $K_{r,r}$, for example, leaving only
components of size $o(r)$ forces us to discard almost all of
at least one side. We encode many choices in a
polynomial-size tree. For each fixed $d$ the tree works simultaneously
for all vertex sets inducing $d$-degenerate subgraphs.

\subsection{The search tree}\label{km:sec3-1}

Call the input graph $J$ the \emph{host} and its vertices \emph{items}.
An item $u$ has a positive integer multiplicity $k_u$, measuring the
cost of discarding it. Write
\[
 k(S)=\sum_{u\in S}k_u\quad(S\subseteq V(J)),\qquad n=k(V(J)).
\]
In the vertex cover application every item has multiplicity one.
We either discard it or place it in a small group. With general
multiplicities it may be costly to discard even one item. We then
allow a third possibility, \emph{promotion}. A promoted item leaves
the current graph, but its decision remains available throughout
the subproblems below it.

\begin{definition}[Search tree]\label[definition]{km:def31}
A \emph{search tree} over $J$ is a rooted tree of recursive calls. A call $x$ has a
set $V_x$ of remaining items, with $V_x=V(J)$ at the root and $V_y\subseteq V_x$ for
each child $y$ of $x$. There are four kinds of calls.

\begin{itemize}

\item At a \emph{leaf}, $V_{x}$ is a \emph{group}, possibly empty.

\item A \emph{choice} call offers one or more alternative children.

\item At a \emph{split} call, the sets of remaining items of the children are pairwise
disjoint and anticomplete in $J$.

\item A \emph{promotion} call promotes one item $u \in V_{x}$ and has a single child
$y$ with $u \notin V_{y}$.

\end{itemize}

A \emph{selection} is a subtree containing the root. At
each of its choice calls it takes exactly one child, and at each of its other calls it
takes all children. An item is \emph{grouped} if it occurs in a selected leaf,
\emph{promoted} if a selected call promotes it, and \emph{discarded} otherwise. The
\emph{width} of the tree is the larger of the maximum group size and the maximum
number of promotions on a root-to-leaf path.
\end{definition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
 call/.style={rounded corners=2pt,draw=inkblue,inner sep=4pt},
 group/.style={draw=black!50,inner sep=4pt},
 used/.style={thick,draw=inkblue}, unused/.style={dashed,draw=black!55}]
\node[call] (a) at (0,0){choice on $\{1,2,3,4,5,6\}$};
\node[call] (b) at (-2.4,-1.2){split on $\{1,2,3,4,5\}$};
\node[call] (c) at (2.4,-1.2){promote $2$};
\node[group] (d) at (-4.2,-2.4){$\{1,2\}$};
\node[group] (e) at (-2.4,-2.4){$\{3\}$};
\node[group] (f) at (-.6,-2.4){$\{4,5\}$};
\node[group] (g) at (2.4,-2.4){$\{1,3,4\}$};
\draw[used] (a)--(b) (b)--(d) (b)--(e) (b)--(f);
\draw[unused] (a)--(c) (c)--(g);
\end{tikzpicture}
\caption{A search tree on six items. Solid edges mark a selection. The split keeps all
three groups and the choice discards item 6. The other selection promotes item 2,
groups items 1, 3 and 4, and discards 5 and 6.}
\label{km:fig3}
\end{figure}

Different children of a split can make their choices independently
(\cref{km:fig3}). Even a small tree may therefore describe exponentially
many selections.

\begin{lemma}[Cliques in a selection]\label[lemma]{km:lem32}
For a nonempty clique $Q$ of $J$, the calls $x$ of a selection with $V_{x} \cap Q\ne
\emptyset$ form a path starting at the root.
\end{lemma}

\begin{proof}
Every ancestor of such a call also meets $Q$. Only a split can have two selected
children, and the anticompleteness condition prevents two of them from meeting $Q$.
\end{proof}

Taking $Q$ to be a singleton shows that the three outcomes for an
item are mutually exclusive. Taking $Q$ to be an edge shows that distinct
groups are anticomplete and that every grouped neighbor of a promoted
item lies below its promotion call.

\begin{lemma}[Search tree]\label[lemma]{km:the33}
Fix an integer $d \ge 1$ and a rational $0 < \eta < 1/4$. Given a host $J \in
\mathcal{C}_{\ell}$ with total multiplicity $n$, we can construct, in deterministic
time polynomial in $n$, a search tree of width at most $c_{\mathrm{width}} \log (n +
2)$, where $c_{\mathrm{width}}$ depends only on $\ell,d,\eta$. For every $S \subseteq
V(J)$ such that $J[S]$ is $d$-degenerate, there is a selection whose set $D$ of
discarded items satisfies
\[
k(D\cap S)\le 7\eta n.
\]
If all multiplicities are one, the tree has no promotions.
\end{lemma}

The tree is constructed without knowing $S$. Only the selection
depends on $S$. The running time is polynomial in the sum of the
multiplicities, which is polynomial in the input length in our
applications.

\begin{corollary}\label[corollary]{km:unitsearch}
Fix an integer $d\ge1$ and a rational $0<\varepsilon\le1$.
For an $n$-vertex graph $J\in\mathcal C_\ell$ with unit multiplicities,
we can construct in deterministic polynomial time a search tree with
no promotions and groups of size $O(\log(n+2))$. For every set $S$ inducing a
$d$-degenerate subgraph, some selection groups all but at most
$\varepsilon n$ vertices of $S$.
\end{corollary}

\begin{proof}
Take $\eta=\varepsilon/7$ in \cref{km:the33}. Every item that is
not discarded belongs to a group.
\end{proof}

\subsection{Branching in dense graphs}\label{km:sec3-2}

Fix $d,\eta$ as in \cref{km:the33}. Work in the independent expansion
of $J$ with $k_u$ copies of each $u$.
Write $\widehat J$ for the graph on surviving copies, $C(u)$ for the
remaining copies of $u$, and $C(S)=\bigcup_{u\in S} C(u)$. An item
remains available as long as one copy survives. Its original
multiplicity $k_u$ stays fixed. For an integer threshold $h\ge1$ set
\[
 C_{\mathrm{high}}=\{x\in V(\widehat J):\deg_{\widehat J}(x)\ge h\}.
\]
Suppose $|C_{\mathrm{high}}|\ge h$. Think of $S$ as the set we
want to preserve. If $S$ is independent, we have a simple choice.
Either remove $C_{\mathrm{high}}$ if it misses $C(S)$, or remove the
neighborhood of any $x\in C_{\mathrm{high}}\cap C(S)$. Both moves
remove at least $h$ copies and lose none from $C(S)$.

Two difficulties arise. First, for $J[S]$ of bounded degeneracy,
even the center of a star may have many neighbors in $S$. Second,
we do not know $S$, and branching on every $x$ may give too many
choices. We address these difficulties in turn.

Assume $J[S]$ is $d$-degenerate and orient it with outdegrees at most $d$. For an edge $u\to v$,
call $v$ an outneighbor of $u$ and $u$ an inneighbor of $v$.
A bound on the size of each item controls the number of copies
of the outneighbors. For the inneighbors we need a bound on their
combined multiplicity.

\begin{definition}[Admissible set]\label[definition]{km:def34}
A set $S$ of items is \emph{admissible} if $J[S]$ has an orientation such that every $u \in S$ satisfies
\[
\deg^+(u)\le d,\qquad \sum_{v:\,v\to u}k_v\le d\,k_u/\eta.
\]
\end{definition}

\begin{lemma}[Trimming]\label[lemma]{km:lem35}
If $J[S]$ is $d$-degenerate, then $S$ contains an admissible subset $S'$ with $k(S
\setminus S') \le \eta n$.
\end{lemma}

\begin{proof}
Orient $J[S]$ with outdegrees at most $d$. The sum of the incoming multiplicities over $S$ is
\[
\sum_{u\in S}\sum_{v:\,v\to u}k_v=\sum_{v\in S}k_v\deg^+(v)\le dn.
\]

Remove each $u$ whose incoming sum exceeds $dk_{u}/\eta$. The removed items have total
multiplicity at most $\eta n$, and restricting the orientation to the remaining set
$S'$ preserves both bounds.
\end{proof}

To limit the branching, we allow the removal of sets other than
single neighborhoods. A move that removes many copies can afford a
longer description. We measure its price in units of a constant
number of bits.

\begin{definition}[Dense configuration and options]\label[definition]{km:def36}
Fix positive $\kappa,\rho$ and an integer $c_{\mathrm{vc}} \ge 1$. A current expansion
$\widehat{J}$ and an integer threshold $h \ge 1$ form a $\kappa$-dense configuration
if the following hold.
\begin{itemize}[leftmargin=2.8em]
\item[(D1)] On each $X \subseteq V(\widehat{J})$ there are at most $(|X| +
1)^{c_{\mathrm{vc}}}$ distinct traces of open neighborhoods.
\item[(D2)] Every item $u$ with $C(u)\ne \emptyset$ satisfies $\eta k_{u} \le |C(u)| \le \kappa h$.
\item[(D3)] $|C_{\mathrm{high}}| \ge h$.
\end{itemize}
An \emph{option} $(Q,b)$ consists of a set $Q \subseteq V(\widehat{J})$ of at least
$\rho bh$ copies and a positive integer $b$, its \emph{price}. It is \emph{good} for
$S$ if $|Q \cap C(S)| \le \eta |Q|$.
\end{definition}

To see the role of (D2), fix an admissible $S'$ and a surviving copy $x$ of $u \in
S'$. The outneighbors of $u$ in $J[S']$ supply at most $d\kappa h$ copies. The
inneighbors supply at most $dk_{u}/\eta$, and $\eta k_{u} \le \kappa h$. Hence
\begin{equation}\label{km:protectednb}
 |N_{\widehat J}(x)\cap C(S')|\le d\kappa h+dk_u/\eta\le d\kappa h(1+\eta^{-2}).
\end{equation}
For $0<\rho\le\kappa$ and sufficiently small $\kappa$, every such
$x$ of degree at least $h$ therefore has a neighborhood that is good
for $S'$ at price one.
The issue is to offer only a constant number of options at this price.

View the neighborhoods of the high-degree copies as rows of a
zero--one matrix, with a column for each copy. Separate columns by
the fraction of rows containing them. When many rows have a large part
in a single frequency range, we can combine parts with little overlap.
The resulting union is large enough to pay for specifying several parts.
When the entries of most relevant rows are spread over many ranges,
we instead rank columns by how often they occur in these small parts
and offer batches of consecutive columns. The trace bound (D1) lets us
use a small family of representatives in both constructions.

\begin{lemma}[Deletion list]\label[lemma]{km:lem37}
For fixed integers $d,c_{\mathrm{vc}} \ge 1$ and rational $0 < \eta < 1/4$, there are
constants $0 < \rho \le \kappa \le 1/4$ and $c_{\mathrm{list}} \ge 1$ such that every
$\kappa$-dense configuration admits a list $\mathcal{L}$ of options satisfying the
following.

\begin{itemize}
\item[(i)] For every admissible set $S$, some option in $\mathcal{L}$ is good for $S$.

\item[(ii)] For every positive integer $b$, at most $2^{c_{\mathrm{list}}b}$ options
have price $b$. All options of price at most $b$ can be generated in deterministic
time $2^{c_{\mathrm{list}}b}n^{c_{\mathrm{list}}}$.
\end{itemize}
\end{lemma}

An option of price $b$ takes $O(b)$ bits to describe. Give $b$ in unary with a terminator, then the
rank among options of that price in $\lceil c_{\mathrm{list}} b\rceil$
bits, starting at zero in a fixed enumeration. Longer descriptions
are affordable because the option removes at least $\rho bh$ copies.

\subsection{The recursive algorithm}\label{km:sec3-3}

Assume $n\ge2$, since otherwise one leaf suffices. We give each
root-to-leaf path a budget. A promotion costs one unit and a dense
option costs its price. A split costs nothing, since a balanced
separator reduces the number of copies in each nontrivial subproblem
by a constant factor.

Set $k_{\mathrm{clique}}=\lceil(d+1)/\eta\rceil$. Choose the trace exponent
$c_{\mathrm{vc}}$ from \cref{km:lem211} for $K_{k_{\mathrm{clique}}}$-free graphs. Use
the resulting constants $\kappa,\rho,c_{\mathrm{list}}$ from \cref{km:lem37} and the
separator constant $c_{\mathrm{sep}}\ge1$ of \cref{km:the28}. Put
\begin{equation}
 L=1+\lceil\log_{3/2}n\rceil,\qquad
 \tau=\frac{\eta^2}{3c_{\mathrm{sep}}^2L},\qquad
 B=\left\lceil\frac{1}{\eta\rho\tau}\right\rceil .
 \label{km:eq1}
\end{equation}
We use $B$ as the initial budget and $L$ as a bound on the number
of splits along a path. In particular,
$\tau L\le\eta$ and $\rho\tau B\ge1/\eta$.

First remove disjoint cliques of $k_{\mathrm{clique}}$ copies greedily until none
remains. By \cref{km:lem23,km:lem211}, every subsequent expansion
satisfies (D1). The root is a choice call with all items and one child. This child
starts the recursion on the remaining copies with budget $B$.

In a call $x$ the remaining items are precisely those with
surviving copies. A \emph{stop} takes an empty leaf as the only
selected child, discarding all remaining items. Use a choice
with a single child for a forced stop or a deterministic removal.
Fix all tie-breaking orders in advance. With budget $b$ proceed
as follows.

\begin{enumerate}
\item Remove the remaining copies of every item $u$ with
$|C(u)|<\eta k_u$. This is the \emph{cleanup} step.

\item Let $n_x$ be the number of copies after cleanup and set
$h_x=\lceil\tau n_x\rceil$. If $n_x\le1/(\kappa\tau)$, return
a leaf grouping all remaining items.

\item If some item satisfies $|C(u)|>\kappa h_x$, take the first
such $u$. If $b=0$, stop. Otherwise promote $u$ and recurse on
$(\widehat J-C(u),b-1)$.

\item If no such item exists, form $C_{\mathrm{high}}$ at threshold
$h_x$. If $|C_{\mathrm{high}}|\ge h_x$, this is a \emph{dense call}.
Offer a stop and one recursive child on $(\widehat J-Q,b-b_Q)$
for every option $(Q,b_Q)$ of \cref{km:lem37} with $b_Q\le b$.

\item In the remaining case we have a \emph{sparse call}. Remove
$C_{\mathrm{high}}$ and a balanced separator $X_{\mathrm{sep}}$
of the rest. Split the surviving items into the connected components
of the host they induce. Make each singleton component a leaf and
recurse on the other components with budget $b$.
\end{enumerate}

Each of Steps 2--5 ends the call if its condition holds.
In Step 4, cleanup and the promotion test ensure (D2). Together with (D1) and the
degree test (D3), this justifies the use of \cref{km:lem37}. In Step 5 use
\cref{km:the28}, taking $X_{\mathrm{sep}} = \emptyset$ if at most one copy remains
after removing $C_{\mathrm{high}}$. If no item survives, give the split one empty
leaf.

All copies of an item with a surviving neighbor are connected through
any copy of that neighbor. Thus every nonsingleton host component
lies in a single component of the surviving expansion and receives
at most $2n_x/3$ copies. Hence any sparse call $y$ strictly below
a sparse call $x$ satisfies
\begin{equation}
 n_y\le 2n_x/3. \label{km:eq2}
\end{equation}
Also, Step 3 requires $|C(u)|>\kappa h_x\ge\kappa\tau n_x>1$ by
Step 2, so unit multiplicities never cause a promotion.

\subsection{The loss at sparse calls and at stops}\label{km:sec3-4}

Bounding the separator size at each call separately gives
$O(\sqrt{\tau}\,n_x)$, too much when summed over $L$ levels.
Instead we account for all appearances of an edge at once.

\begin{lemma}[Sparse calls]\label[lemma]{km:lem39}
In any selection, the sets $C_{\mathrm{high}}$ and the separators at sparse calls
together remove at most $2\eta n$ copies.
\end{lemma}

\begin{proof}
Sum over the sparse calls of a selection. Each copy follows a single path,
which has at most $L$ sparse calls by \eqref{km:eq2}. Hence
$\sum_x n_x\le nL$. Since $|C_{\mathrm{high}}|<\lceil\tau n_x\rceil$
at these calls, the high-degree sets cost at most $\tau nL\le\eta n$.

Let $m_x$ count edges just after removing $C_{\mathrm{high}}$
and before separation at $x$. We claim that
\[
 \sum_x \frac{m_x}{n_x}\le 3\tau n.
\]
For each copy $v$ let $x(v)$ be the last such stage at which $v$
is present, if any. For an edge $uv$ ever counted, $x(u)$ and
$x(v)$ lie on the same path, since a split cannot separate adjacent
surviving copies. Charge the edge to the endpoint whose last stage
comes first, breaking ties arbitrarily. If this endpoint is $v$,
then $x(v)$ is the last stage counting the edge. By \eqref{km:eq2}
the total contribution of the edge is at most
\[
 \frac{1}{n_{x(v)}}\sum_{j\ge0}(2/3)^j=\frac{3}{n_{x(v)}}.
\]
All edges charged to $v$ are present together at $x(v)$, where
its degree is less than $\tau n_{x(v)}$. Hence $v$ is charged at
most $3\tau$, proving the claim.

By Cauchy--Schwarz the separators cost at most
\[
 c_{\mathrm{sep}}\sum_x\sqrt{m_x}
 \le c_{\mathrm{sep}}\sqrt{\Big(\sum_x n_x\Big)\Big(\sum_x m_x/n_x\Big)}
 \le c_{\mathrm{sep}}n\sqrt{3\tau L}=\eta n .
\]
\end{proof}

Fix an admissible $S'$. At every dense call designate one option
$(Q_x,b_x)$ good for $S'$ in the full list of \cref{km:lem37}.
A selection \emph{following} $S'$ takes this option if affordable
and stops otherwise. It also stops at a promotion with zero budget.
The designation is only for the analysis. The algorithm generates
only the affordable options.

\begin{lemma}[Stops]\label[lemma]{km:lem310}
A selection following $S'$ discards at most $\eta n$ copies at stops.
\end{lemma}

\begin{proof}
Consider the calls $x$ that reach a promotion or dense rule, including those that
stop. For a promotion put $b_{x} = 1$ and $R_{x} = C(u)$ for the chosen item $u$. At a
dense call put $R_{x} = Q_{x}$. Thus $R_{x}$ is the set of copies that would leave at
this price if the budget sufficed. Since $\rho \le \kappa$, both rules give
\begin{equation}
|R_x|\ge\rho b_xh_x\ge\rho\tau b_xn_x. \label{km:eq5}
\end{equation}

The sets $R_{x}$ are disjoint. At a stop there are no further moves below $x$. At any
other such call we remove $R_{x}$ before recursing. Incomparable calls in the
selection have disjoint copies because they lie below distinct children of a split.
Consequently
\begin{equation}
\sum_x b_xn_x\le n/(\rho\tau). \label{km:eq6}
\end{equation}

Read the left side as charging each present copy $b_{x}$ at every such call $x$. A
copy reaching a stop with budget $b$ was present at every move on its path. These
moves charged it $B - b$, and the unaffordable move charges it more than $b$. By
\eqref{km:eq6} and \eqref{km:eq1}, at most $n/(\rho \tau B) \le \eta n$ copies can
reach a stop.
\end{proof}

\subsection{Width, running time, and total loss}\label{km:sec3-5}

\begin{proof}[Proof of \cref{km:the33}]
Groups have at most $1/(\kappa\tau)$ items and each path has at most
$B$ promotions. The width is therefore $O(\log n)$. The depth is
$O(B+L)$, since each recursive step spends budget or makes a sparse
split, with at most one cleanup between steps.

At any depth, group the nonempty calls by the sequence of dense
options taken on their paths. These sequences use $O(B)$ bits.
Two calls with the same sequence must first diverge at a split,
since different alternatives at a dense call have distinct codes
and a stop leads only to an empty leaf. Thus the calls in each group
have disjoint copies and number at most $n$. This bounds the total
number of nonempty calls by $2^{O(B)}n^{O(1)}$. Each generates only
polynomially many children in polynomial time by
\cref{km:lem37,km:the28}, since $B=O(\log n)$ and the algorithm
generates only affordable options. Preprocessing takes polynomial
time by enumeration.

Fix $S$ such that
$J[S]$ is $d$-degenerate. By \cref{km:lem35} there is an admissible $S' \subseteq S$
with $k(S \setminus S') \le \eta n$. Take a selection following $S'$ and let $D$ be
its discarded items.

Each discarded item loses all its copies. To bound $k(D\cap S')$,
count all removed copies of $S'$ except those set aside at promotions.
Each clique removed in preprocessing represents distinct pairwise
adjacent items, of which at most $d+1\le\eta k_{\mathrm{clique}}$
belong to $S'$. Preprocessing thus costs at most $\eta n$.
Cleanup costs at most $\eta n$ because it removes fewer than
$\eta k_u$ copies of $u$ and can do so only once per item.
The chosen dense options remove disjoint sets and lose at most an
$\eta$ fraction of each, for another $\eta n$. Sparse calls and stops
together cost at most $3\eta n$ by \cref{km:lem39,km:lem310}.
Including the initial trimming gives
\[
 k(D\cap S)\le k(S\setminus S')+k(D\cap S')\le\eta n+6\eta n=7\eta n.
\]
\end{proof}

\section{From additive error to approximation schemes}\label{km:sec4}

\subsection{Weighted vertex cover}\label{sec:vc}

Write $\mathrm{vc}_w(G)$ for the minimum weight of a vertex cover of $G$.
An independent set of weight $a$ gives a cover of weight
$w(V(G))-a$. Thus any additive error in maximizing the former
is exactly the additive error in minimizing the latter. The search
incurs an error proportional to $w(V(G))$. We first reduce to a
graph in which this weight is at most twice the optimum.

\begin{lemma}[Nemhauser and Trotter \cite{NT75}]\label[lemma]{km:lem41}
Given $G$ with nonnegative vertex weights, we can find in polynomial time a partition
$V_{\mathrm{out}},V_{\mathrm{half}},V_{\mathrm{in}}$ of $V(G)$ such that
$V_{\mathrm{out}}$ is independent, $N_{G}(V_{\mathrm{out}}) \subseteq
V_{\mathrm{in}}$, and $G_{\mathrm{half}} = G[V_{\mathrm{half}}]$ satisfies
\begin{equation}
\mathrm{vc}_w(G)=w(V_{\mathrm{in}})+\mathrm{vc}_w(G_{\mathrm{half}})\qquad\text{and}\qquad
w(V_{\mathrm{half}})\le 2\,\mathrm{vc}_w(G_{\mathrm{half}}). \label{km:eq7}
\end{equation}
\end{lemma}

\begin{proof}
Make two copies $v_{L},v_{R}$ of each vertex, both of weight $w_{v}$, and replace each
edge $uv$ by $u_{L}v_{R}$ and $v_{L}u_{R}$. Find a minimum-weight cover of this
bipartite graph by a minimum cut. Indeed, direct its edges from
left to right with capacity greater than twice the total weight of
$G$. Join a source to the left copies and the right copies to a
sink, with capacities equal to the copy weights. A minimum cut
selects the left copies on the sink side and the right copies on
the source side. These cover every edge, and every cover induces
a cut of the same cost. Put $v$ in
$V_{\mathrm{out}},V_{\mathrm{half}},V_{\mathrm{in}}$ according as zero, one or two
copies are chosen. Every neighbor of a vertex in $V_{\mathrm{out}}$ belongs to
$V_{\mathrm{in}}$.

Fix any cover $C$ of $G$. We claim that
\[
 w(V_{\mathrm{in}}\setminus C)\le w(V_{\mathrm{out}}\cap C).
\]
To see this, drop one copy of every vertex in $V_{\mathrm{in}}\setminus C$
and add one copy of every vertex in $V_{\mathrm{out}}\cap C$. Whenever
a vertex now has a single chosen copy, choose the left one. If both
ends of an original edge have a chosen copy, their two left copies
cover both new edges. Otherwise one end is in $V_{\mathrm{out}}\setminus C$,
so the other lies in $V_{\mathrm{in}}\cap C$ and has both copies.
The modified set is a cover, proving the claim by optimality.

Thus $V_{\mathrm{in}} \cup (C \cap V_{\mathrm{half}})$ covers $G$ at no greater cost
than $C$. Conversely every cover of $G_{\mathrm{half}}$ extends by $V_{\mathrm{in}}$,
proving the equality in \eqref{km:eq7}. Taking both copies of every vertex in a minimum cover of $G$
costs $2\mathrm{vc}_w(G) \ge 2w(V_{\mathrm{in}}) + w(V_{\mathrm{half}})$, giving the
inequality.
\end{proof}

\begin{lemma}[Additive approximation for independent set]\label[lemma]{km:lem42}
For every fixed rational $0 < \varepsilon \le 1$ there is a polynomial-time algorithm
that, given $G \in \mathcal{C}_{\ell}$ with nonnegative vertex weights, finds an
independent set $I$ satisfying
\[
w(I)\ge w(I')-\varepsilon\,w(V(G))\qquad\text{for every independent set $I'$ of $G$.}
\]
\end{lemma}

\begin{proof}
Put $W = w(V(G))$ and return the empty set if $W = 0$. We allow half the error for
rounding and half for the search. Set
\[
\Delta=\frac{\varepsilon W}{2|V(G)|},\qquad
k_v=\lfloor w_v/\Delta\rfloor.
\]
Form the independent expansion $J$ with $k_v$ copies of $v$.
By \cref{km:lem23}, $J\in\mathcal C_\ell$, and its order is
$n=\sum_v k_v\le W/\Delta=2|V(G)|/\varepsilon$.

Treat each copy as a separate item of multiplicity one. Apply
\cref{km:unitsearch} with $d=1$ and accuracy $\varepsilon/2$.
At a leaf find a largest independent set by exhaustive search.
At a choice take the largest child solution, and at a split take
the union of the child solutions. The union is independent since
the children are pairwise anticomplete. Induction gives a largest
independent set $I^+$ obtainable from the groups of any selection.
The tree has polynomial size and each group has logarithmic size,
so the computation takes polynomial time.

Return the set $I$ of original vertices represented in $I^+$.
It is independent since all copies of adjacent vertices are adjacent.
Also $w(I)\ge\Delta\sum_{v\in I}k_v\ge\Delta|I^+|$.
For any independent set $I'$ of $G$, its set $S$ of copies in $J$
is independent. Some selection groups at least $|S|-\varepsilon n/2$
of these copies. Hence
\[
 \begin{aligned}
 w(I)&\ge\Delta|I^+|\ge\Delta|S|-\varepsilon n\Delta/2\\
     &\ge w(I')-\Delta|I'|-\varepsilon W/2
      \ge w(I')-\varepsilon W.
 \end{aligned}
\]
\end{proof}

\begin{proof}[Proof of \cref{km:the11}]
Compute the partition of \cref{km:lem41}. The induced subgraph $G_{\mathrm{half}}$
belongs to $\mathcal{C}_{\ell}$, so we can apply \cref{km:lem42} to it with accuracy
$\varepsilon /2$. For the resulting independent set $I$, return $V_{\mathrm{in}} \cup
(V_{\mathrm{half}} \setminus I)$. Comparing $I$ with the complement of an optimum
cover of $G_{\mathrm{half}}$ and using \eqref{km:eq7} gives
\[
\begin{aligned}
 w(V_{\mathrm{in}})+w(V_{\mathrm{half}}\setminus I)
 &\le w(V_{\mathrm{in}})+\mathrm{vc}_w(G_{\mathrm{half}})
     +\tfrac{\varepsilon}{2}w(V_{\mathrm{half}})\\
 &\le\mathrm{vc}_w(G)+\varepsilon\,\mathrm{vc}_w(G_{\mathrm{half}})
 \le(1+\varepsilon)\,\mathrm{vc}_w(G).
\end{aligned}
\]
\end{proof}

\subsection{Deletion to a hereditary class}\label{km:sec5}

For vertex cover the reduction in \cref{km:lem41} bounds the total
weight on the remaining instance. For other deletion problems we
allow the algorithm to work with a tentative fractional solution
and to return evidence against it when the additive error would
be too large.
We use a variant of the round-or-cut method of Carr et al.~\cite{CFLP00}
to limit the weight on which we pay an additive error.

A graph class is \emph{hereditary} if it is closed under taking induced
subgraphs. Fix a hereditary input class $\mathcal G$ and a nonempty
hereditary target class $\mathcal P$ recognizable in polynomial time.
Graphs may have vertex colors, which induced subgraphs inherit.
A \emph{deletion} is a set $Z\subseteq V(G)$ with $G-Z\in\mathcal P$.
Write $\OPT(G)$ for its minimum weight and $\mathbf1_Z$ for the
indicator vector of $Z$.

Think of $f_v$ as the fraction of vertex $v$ we propose to delete.
We round fractions close to one up to one and work on the remaining
graph. There we ask for either a cheap deletion or a direction in
which to move $f$ closer to the indicator of every deletion.

\begin{definition}[Residual routine]\label[definition]{km:def51}
Fix a rational $0<\delta\le1/2$. A \emph{residual routine} takes a
positively weighted graph $G\in\mathcal G$, a deletion $Z_0$,
a rational $\omega>0$ and a rational vector $f$ satisfying
\[
 w(Z_0)\le\omega,\qquad 0\le f_v\le1-\delta,\qquad w\cdot f\le2\omega.
\]
It returns a deletion of weight at most $(1+\delta)\OPT(G)+\delta\omega$
or a \emph{separating direction}, a rational vector $g\in[-1,1]^{V(G)}$
such that
\[
 g\cdot(\mathbf1_Z-f)\ge\delta/2\qquad\text{for every deletion }Z.
\]
The bit length of $g$ must be polynomial in the input length excluding $f$.
\end{definition}

\begin{lemma}[Residual problem]\label[lemma]{km:lem52}
If there is a polynomial-time residual routine for every such $\delta$,
minimum-weight deletion to $\mathcal P$ admits a PTAS on $\mathcal G$.
\end{lemma}

\begin{proof}
Fix a rational $0<\varepsilon\le1$. Delete all zero-weight vertices
for free. Heredity ensures that this preserves the optimum.

We first improve a given deletion $Z_0$ of weight $\omega$ with
$0<\OPT(G)\le\omega\le3\OPT(G)$. Put $s=|V(G)|$,
$\delta=\varepsilon/16$ and $\alpha=\delta/(2s)$. Start at $f=0$.
Keep $f_v=0$ whenever $w_v>\omega$, since no optimum contains such
a vertex. Call the other coordinates \emph{free}.

In each round choose $g$ by the following rules. Set all unspecified
coordinates to zero.
\begin{enumerate}
\item If $w\cdot f>2\omega$, set $g_v=-w_v/\omega$ on the free coordinates.
\item Otherwise put $T=\{v:f_v>1-\delta\}$. Run the residual routine on
$G-T$ with $Z_0\setminus T$, the restricted $f$ and the same $\omega$.
Heredity makes $Z_0\setminus T$ a deletion there. If the routine returns
a direction, copy it into $g$ on the free coordinates of $G-T$.
If it returns a deletion $Y$, record $T\cup Y$ and set
$g_v=-w_v/\omega$ on $T$.
\end{enumerate}
Replace $f$ by $f+\alpha g$, clipping each coordinate to $[0,1]$.
After $\lfloor4s^2/\delta^2\rfloor+1$ rounds return the lightest
recorded deletion.

Fix an optimum $Z^*$ and put $z=\mathbf1_{Z^*}$. We claim that
every round that fails to record a $(1+\varepsilon)$-approximation
satisfies
\begin{equation}
 g\cdot(z-f)\ge\delta/2. \label{km:eq8}
\end{equation}
In the first case the left side is $(w\cdot f-\OPT(G))/\omega>1$.
If the routine returns a direction, apply its guarantee to
$Z^*\setminus T$. In both cases the nonfree coordinates contribute
zero since $z_v=f_v=0$ there.

Suppose we record $T\cup Y$. The extra cost of rounding is controlled
by $g$ on $T$. Indeed, $w(T)\le2\omega/(1-\delta)\le3\omega$, so
\[
 w(T\setminus Z^*)
 =\omega\,g\cdot(z-f)+\sum_{v\in T}w_v(1-f_v)
 \le\omega\,g\cdot(z-f)+3\delta\omega.
\]
Comparing $Y$ with $Z^*\setminus T$ gives
\[
 w(T\cup Y)\le(1+\delta)\OPT(G)+\delta\omega+w(T\setminus Z^*).
\]
If \eqref{km:eq8} fails, this is at most
$(1+\delta)\OPT(G)+(9/2)\delta\omega\le(1+\varepsilon)\OPT(G)$,
as claimed.

Clipping cannot increase the Euclidean distance to $z$.
Since $\|g\|_2^2\le s$, in every unsuccessful round the change in
squared distance is at most
\[
 -2\alpha g\cdot(z-f)+\alpha^2s\le-\delta^2/(4s).
\]
The initial squared distance is at most $s$, so some round succeeds.
The product of the denominators of all increments so far is a common
denominator for the coordinates of $f$, even after clipping. Its bit
length is polynomial by \cref{km:def51} and the bound on the number
of rounds.

To obtain the initial deletion, process the induced subgraphs on
successive prefixes of the vertices in nonincreasing order of weight.
For a prefix in $\mathcal P$ take the empty deletion. Otherwise add
the last vertex to the approximate deletion for the preceding prefix.
The last vertex is cheapest in the prefix, so its weight is at most
the current optimum. Since the optimum is nondecreasing by heredity,
the resulting deletion costs at most $2+\varepsilon\le3$ times the
current optimum. Improve it by the procedure just proved. Induction
gives the desired approximation on every prefix.
\end{proof}

\section{Preserving short connections}\label{vd:sec3}

A split with $O(\log N)$ ancestor promotions can have
$2^{\Theta(\log N\log\log N)}$ partitions of the promoted vertices,
where $N=k(V(J))$. We seek a polynomial list that suffices for
connections witnessed by short paths. Our idea is to record
$O(\log N)$ edges and try every subset. If each path can be replaced
by a walk using recorded or host edges on the vertices of that path,
then replacements for disjoint paths cannot meet. This lets us
recover whole partitions. The list only restricts the search.
We must still verify connectivity in the graph being processed.

A call may \emph{forbid} an item without removing its copies.
An item is \emph{visible} in a selection if it is promoted or grouped
and no selected call forbids it. For a split $s$, write $A_s$ for
the items promoted by its ancestors and $R_s$ for the union of the
remaining sets of its children.

\begin{lemma}[Short connections]\label[lemma]{vd:lem32}
Fix integers $d,h\ge1$ and a rational $0<\xi<1$. For $J\in\mathcal C_\ell$
we can construct in deterministic time polynomial in $N$ a search tree
of width $O(\log(N+2))$ with visibility decisions. At each split $s$ the
path from the root determines a graph $L_s$ on host vertices with
$O(\log(N+2))$ vertices and edges, containing the graphs at all earlier
splits on this path.

For every $S$ inducing a $d$-degenerate subgraph of $J$ there are a
selection and a set $D$ with $k(D\cap S)\le\xi N$ such that every vertex
of $S\setminus D$ is visible. At every selected split $s$, each path
of at most $h$ edges in $J[(A_s\cup R_s)\cap(S\setminus D)]$ with ends
in $A_s$ has a walk in $L_s$ joining its ends using only vertices of
the path.
\end{lemma}

We record the ends of a path as an edge and forbid its internal
vertices and their neighbors of small multiplicity. This rules out
every competing path whose interior consists of such small items
and touches the chosen interior. The following bound explains why
we can afford to take a maximal collection of paths with pairwise
anticomplete interiors.

\begin{lemma}\label[lemma]{km:lem27}
Suppose $J\in\mathcal C_\ell$, $J[X]$ is $d$-degenerate, and
$\mathcal K$ consists of pairwise anticomplete connected sets outside
$X$, each with at most $q$ neighbors in $X$. At most
$2^{2d+q+\ell-2}|X|$ nonadjacent pairs in $X$ have neighbors in a
common member of $\mathcal K$.
\end{lemma}

\begin{proof}
Following Lokshtanov et al.~\cite[Lemma~4.9]{LPSXZ26}, orient $J[X]$
with outdegrees at most $d$. Sample each vertex of $X$ independently
with probability $1/2$ and keep the sampled vertices with no sampled
outneighbor. The resulting set $Y$ is independent.

Fix a witness in $\mathcal K$ for each pair. With probability at least
$2^{-2d-q}$ the pair is exactly the neighborhood of its witness in $Y$.
Indeed, it suffices to sample both ends and miss their outneighbors
and the other neighbors of the witness in $X$. This specifies at most
$2+2d+(q-2)$ independent choices.

Let $F$ be the graph on $Y$ of the pairs exposed this way. Their
witnesses are distinct, so contracting them after deleting all other
vertices outside $Y$ gives $\mathrm{sub}(F)\in\mathcal C_\ell$.
Thus $F$ has no $K_\ell$ minor. Indeed, given a model of $K_\ell$ in
$F$, enlarge each branch set by the subdivision vertices of a spanning
tree in it. The enlarged sets are anticomplete in $\mathrm{sub}(F)$.
One subdivision vertex for an edge between each pair of branch sets
now gives an induced model of $\mathrm{sub}(K_\ell)$, a contradiction.
By Mader's bound~\cite{Mad67}, a graph with no $K_\ell$ minor has
at most $2^{\ell-2}$ edges per vertex. If $p$ is the number of
pairs in the statement, linearity of expectation gives
\[
 2^{-2d-q}p\le\mathbb E|E(F)|\le 2^{\ell-2}\mathbb E|Y|
 \le 2^{\ell-2}|X|.
\]
\end{proof}

\subsection{Construction of the search tree}\label{vd:sec3-2}

For $N<2$ a single leaf proves the result. Assume $N\ge2$ and use
the search of \cref{km:sec3-3} with $n=N$ and $\eta=\xi/24$. We modify the budget, add tests just before
each split and guess one bit for certain items. None of these
operations requires $S$.

At a sparse call $s$, let $N_s$ be the number of copies before
removing high-degree copies and the separator, and put $p_s=\tau N_s$.
Any ancestor promotion $x$ satisfies $k_x>\kappa p_s$, since the copy
count can only decrease. We introduce $h$ successively smaller scales.
At each scale we will name the large items and bound the cost of
forbidding neighborhoods among the small ones.

Let $B_0=2^{2d+hd+\ell-2}$ be the coefficient in \cref{km:lem27} for
$q=hd$. Choose a rational $\lambda>0$ with $\lambda<\eta/d$ and
$6h^2 B_0\lambda/\eta\le\xi/3$. Set
\[
 \gamma_0=\kappa,\qquad
 \beta_i=\lambda\gamma_i,\qquad
 \gamma_{i+1}=\kappa\beta_i\qquad(0\le i<h).
\]
An item $x$ is \emph{light at stage $i$} of $s$ if
$k_x<\gamma_{i+1}p_s$. Preserve $\tau,L$ from \eqref{km:eq1}
and increase the initial budget to $\lceil1/(\eta\rho'\tau)\rceil$,
where $\rho'=\rho\min_{i<h}\beta_i$.

After removing the separator, run the following test for each
$i=0,\ldots,h-1$ in order. Clean up items with fewer than
$\eta k_x$ copies. Restrict the expansion to items light at this
stage and set $H_i=\lceil\beta_i p_s\rceil$. While at least $H_i$
copies in the restriction have degree at least $H_i$ there, branch
as in a dense call, offering a stop and the affordable options of
\cref{km:lem37}. After each removal clean up again. The restriction
inherits (D1). Cleanup gives the lower bound in (D2), and each
light item has fewer than $\kappa H_i$ copies by the definition
of $\gamma_{i+1}$. The loop condition gives (D3). At the end of the loop remove
all copies of degree at least $H_i$ in the restriction.

After all tests do a final cleanup. If nothing remains, terminate
with an empty leaf. Otherwise propose a split into host components
of the surviving items $R_s$, with singleton components made leaves.

\begin{lemma}[Light neighborhoods]\label[lemma]{vd:light}
Let $J_{si}$ be the subgraph of $J[R_s]$ induced by the items light
at stage $i$. Every closed neighborhood in $J_{si}$ has total
multiplicity at most
\begin{equation}
 (\beta_i/\eta+\gamma_{i+1})p_s\le 2\beta_i p_s/\eta .
 \label{vd:eq3}
\end{equation}
\end{lemma}
\begin{proof}
After the test the restricted degree of each surviving copy is at most
$H_i-1<\beta_i p_s$ and can only decrease. Each surviving neighbor
$y$ contributes at least $\eta k_y$ copies. This bounds the open
neighborhood by $\beta_i p_s/\eta$, and the item itself contributes
less than $\gamma_{i+1}p_s$.
\end{proof}

Just before each promotion guess a bit called a \emph{flag} for
the promoted item. At each proposed split $s$ guess flags for
all $x\in R_s$ with $k_x\ge\gamma_h p_s$. Reuse earlier flags on
the branch. A zero flag forbids the item. Require the items with
flag one on the branch to induce a $d$-degenerate graph. Implement
guesses by choice calls, with all new flags zero as one valid choice.

For a proposed split $s$ let $P_0$ consist of the promotions in
$A_s$ with flag one. Let $F_0$ be those in $P_0$ promoted since the
preceding split, or $P_0$ at the first split. For $1\le i\le h$ put
\[
 P_i=P_0\cup\{x\in R_s:k_x\ge\gamma_i p_s,\ x\text{ has flag one}\},
 \qquad F_i=P_i\setminus P_{i-1}.
\]
Thus every member of $P_i$ has multiplicity at least $\gamma_i p_s$.
We only record pairs with at least one new endpoint in $F_i$.

For each $0\le i<h$ consider paths of at most $h$ edges between
nonadjacent items of $P_i$ with at least one end in $F_i$.
Require the interior to lie in $J_{si}$ and to have at most $hd$
neighbors in $P_i$. Greedily take a maximal collection of these paths
with distinct unordered end pairs and pairwise anticomplete interiors,
in a fixed order. Record each end pair as an edge. Forbid the closed
neighborhoods in $J_{si}$ of all internal vertices of the chosen
paths. Forbidding affects only visibility. The copies, flags
and subsequent path searches stay unchanged. All prohibitions on an
item occur while it is still present, so its visibility is known as
soon as it is promoted or grouped.

To bound the description length, let $u_s$ count new flags at the
split, including zeros, and $e_{si}$ count pairs recorded at stage $i$.
Set
\[
 b_s=u_s+\sum_{i=0}^{h-1} e_{si},\qquad
 C=\frac1{\gamma_h}+\sum_{i=0}^{h-1}\frac{3B_0}{\gamma_i}.
\]
If the sum of $b_s$ on the branch would exceed $3C/(\xi\tau)$,
replace the proposed split by a stop. Otherwise accept the split.
Let $L_s$ consist of all items with flag one so far on the branch,
all host edges among them and all edges recorded on the branch.
Each accepted split retains the entire graph of the preceding one.

The new limit bounds the number of recorded edges and split flags
on a branch by $O(\log N)$. The search budget also bounds promotions
and their flags by $O(\log N)$. The degeneracy check bounds the
host edges of $L_s$ by $d|V(L_s)|$. Group sizes obey the original
bound, so the width is logarithmic.

Even a rejected proposal uses only $O(\log N)$ new flags, since
each such item has at least $\eta\gamma_h p_s$ surviving copies.
Thus the dense choices and flags together use $O(\log N)$ bits
along any branch. Encode them in order, distinguishing the two
kinds of choices by a bit. The preceding choices on a path determine
which items need flags. The depth remains logarithmic, since each
sparse call adds a constant number of stages and every extra dense
choice costs at least one unit of budget. As in \cref{km:sec3-5},
at a given depth two nonempty calls with the same code can first
diverge only at a split, so there are at most $N$ such calls per
code. This gives polynomial size. Each call takes polynomial time
by \cref{km:lem37} and enumeration of paths of length at most $h$.

\subsection{The comparison selection}\label{vd:sec3-3}

Fix $S$ as in \cref{vd:lem32}. Trim it by \cref{km:lem35} to an
admissible $S'\subseteq S$ with $k(S\setminus S')\le\eta N$.
For the analysis only, first omit the stopping rule for the sum
of $b_s$, keeping the search budget. Follow $S'$ at every dense
choice, including those in the tests. Admissibility passes to
restrictions, so a good option exists in the full list. Stop if it
is unaffordable. Set each requested flag to one precisely for members
of $S'$. These guesses pass the degeneracy check since $S'\subseteq S$.
Call this the \emph{comparison selection}.

\begin{lemma}\label[lemma]{vd:initialloss}
In the comparison selection the multiplicity trimmed plus the number
of copies of $S'$ removed outside promotions is at most $8\eta N$.
\end{lemma}
\begin{proof}
The extra removals preserve the shrinkage bound \eqref{km:eq2}. Thus
$\sum_s N_s\le LN$ over sparse calls. The edge-counting argument of
\cref{km:lem39} still applies, since the tests only remove more copies.
Ordinary high-degree sets and separators therefore cost at most
$2\eta N$. The last removal in each test costs at most
$H_i-1<\beta_i p_s$ copies, adding at most
$\sum_s p_s\sum_i\beta_i\le\tau LN\le\eta N$ since $\sum_i\beta_i\le1$.

A proposed option of price $b$ in a test removes at least
$\rho bH_i\ge\rho' b\tau N_s$ copies. This covers a charge of $b$
to every copy still present, even outside the restriction, with
the same scaling as in \cref{km:lem310} using $\rho'$.
Thus budget stops cost at most $\eta N$. Trimming, clique removal,
cleanup and good dense options each cost at most $\eta N$ as in
\cref{km:the33}. All dense removals are disjoint and cleanup can
remove the last copies of any item only once.
\end{proof}

\begin{lemma}[Preservation of paths]\label[lemma]{vd:paths}
In the comparison selection, let $Q$ be a path of at most $h$ edges
in $J[(A_s\cup R_s)\cap S']$ with ends in $A_s$. If $Q$ avoids
forbidden items, its ends are joined in $L_s$ by a walk using only
vertices of $Q$.
\end{lemma}
\begin{proof}
A path of length zero needs no edge. Otherwise cut $Q$ at
every internal vertex in $A_s$. For each resulting segment go back
along the branch to the first split after the later of its two
endpoint promotions. Such a split exists since $s$ itself follows
both promotions. At that split both ends belong to $P_0$ and the
later promotion belongs to $F_0$. The interior still consists of
remaining items, since each of them survives to $R_s$. Any walk
found there persists in $L_s$. Thus it suffices to handle one
such segment at that split, which we now denote by $s$.

At stage $i$ consider a segment with ends in $P_i$, one in $F_i$,
and interior in $R_s\setminus P_i$. If the ends are adjacent, use
the host edge. Otherwise there are two cases.

If every internal vertex is light, the segment is eligible for
the greedy collection. Indeed, for any internal $z$ an edge to
$P_i$ must point out of $z$ in the admissible orientation of $J[S']$.
Even one incoming neighbor there would contribute at least
$\gamma_i p_s$ to its incoming multiplicity, whereas
\[
 dk_z/\eta < d\gamma_{i+1}p_s/\eta < \gamma_i p_s.
\]
Thus the interior has at most $hd$ neighbors in $P_i$.
If the end pair was not recorded, our segment could be added to
the collection. Its interior neither meets nor is adjacent to any
chosen interior, since it lies in $J_{si}$ and avoids the forbidden
closed neighborhoods. This contradicts maximality. Use the recorded
edge, regardless of which path supplied it.

Otherwise every nonlight internal vertex has multiplicity at least
$\gamma_{i+1}p_s\ge\gamma_h p_s$. It received flag one since it lies
in $S'$, so it belongs to $P_{i+1}\setminus P_i=F_{i+1}$. Cut at all
such vertices. Each new segment has an end in $F_{i+1}$, has no
internal vertex in $P_{i+1}$, and is strictly shorter. In particular,
at stage $i$ each segment has at most $h-i$ edges, so the last stage
needs only host edges. Concatenating the replacements proves the
claim (\cref{fig:connections}).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.95cm,y=.9cm,font=\small]
\foreach \i in {0,5,10}{
 \draw[black!40,thick] (\i,0)--(\i+3,0);
 \foreach \x/\name in {0/x,1/u,2/v,3/y}{
 \node[below=1pt] at (\i+\x,0){$\name$};
 \fill[black!50] (\i+\x,0) circle (1.6pt);
}
 \foreach \x in {0,3}{\fill[inkblue] (\i+\x,0) circle (2.7pt);}
}
\draw[inkgreen,thick,dashed] (0,0) to[bend left=32] (3,0);
\draw[inkblue,thick] (5,0)--(6,0) (10,0)--(13,0);
\draw[inkgreen,thick,dashed] (6,0) to[bend left=42] (8,0);
\foreach \x in {6,11,12}{\fill[inkblue] (\x,0) circle (2.7pt);}
\node at (1.5,1.05){$x,y$};
\node at (6.5,1.05){$x,u,y$};
\node at (11.5,1.05){$x,u,v,y$};
\end{tikzpicture}
\caption{Three ways to preserve the connection between $x$ and $y$
along a path $xuvy$. The sequences above the drawings use host edges
(solid blue) and recorded edges (dashed green). Only vertices on
the original path are used.}
\label{fig:connections}
\end{figure}

\subsection{Counting all recorded pairs}\label{vd:sec3-4}

It remains to pay for forbidden neighborhoods and for the stops
imposed by the limit on $\sum_s b_s$. Both costs depend on the
number of recorded pairs. Bounding that number separately at each
split could count the same promoted items on many branches.
We count pairs together at splits of comparable size.

\begin{lemma}\label[lemma]{vd:count}
For each $0\le i<h$, the comparison selection satisfies
\begin{equation}
 \sum_s p_s e_{si}\le 3 B_0 N/\gamma_i .
 \label{vd:eq4}
\end{equation}
\end{lemma}
\begin{proof}
Fix $r>0$ and consider the splits with $2p_s/3<r\le p_s$. These
are pairwise incomparable by \eqref{km:eq2}. Let $P$ be the union
of their sets $P_i$. Every $x\in P$ satisfies $k_x\ge\gamma_i r$.

The sets $R_s$ are pairwise anticomplete. Every promotion common to
two branches belongs to both local sets $P_i$ if it has flag one.
Thus a vertex of $P$ outside the local $P_i$ lies on a different
branch after it separated from the branch of $s$, and has no neighbor
in $R_s$. It follows that the chosen interiors over all these splits
are pairwise anticomplete, disjoint from $P$, and each has at most
$hd$ neighbors in $P$. Moreover, every recorded pair has an end in
$F_i$ belonging only to its branch. For $i=0$ this is precisely why
we require a promotion since the preceding split. Hence the pairs
are distinct across splits.

Since $P\subseteq S'$, \cref{km:lem27} gives
\[
 \sum_{s:\,2p_s/3<r\le p_s} e_{si}
 \le B_0|P|\le B_0\,|\{x:k_x\ge\gamma_i r\}|.
\]
Integrate over $r>0$. Each split contributes on an interval of length
$p_s/3$, each item on an interval of length $k_x/\gamma_i$. This
gives \eqref{vd:eq4} since $\sum_x k_x=N$.
\end{proof}

Each recorded pair costs at most $h$ closed neighborhoods.
By \eqref{vd:eq3} and \eqref{vd:eq4}, the total multiplicity forbidden
by these neighborhoods in the comparison selection is at most
\[
 \sum_{i=0}^{h-1}\frac{2h\beta_i}{\eta}\sum_s p_s e_{si}
 \le\frac{6h^2 B_0\lambda}{\eta}N\le\xi N/3.
\]

\begin{lemma}\label[lemma]{vd:length}
Imposing the limit on $\sum_s b_s$ discards at most $\xi N/3$
surviving copies at the additional stops in the comparison selection.
\end{lemma}
\begin{proof}
Before imposing the limit, each item counted by $u_s$ has multiplicity
at least $\gamma_h p_s$ and is counted only once, since its calls
in the selection form a single path by \cref{km:lem32}. By \eqref{vd:eq4},
\[
 \sum_s p_s b_s
 \le N/\gamma_h + \sum_{i=0}^{h-1}3B_0 N/\gamma_i = CN .
\]
Charge $b_s$ to the $N_s$ copies present at the start of the sparse
call, including the proposed charge at each new stop. Since
$p_s=\tau N_s$, the total charge is at most $CN/\tau$.
Each copy surviving to a new stop has been charged more than
$3C/(\xi\tau)$, proving the bound.
\end{proof}

\begin{proof}[Proof of \cref{vd:lem32}]
Take the comparison selection truncated by these stops, and let $D$
be the union of all invisible items and $S\setminus S'$. No zero flag
forbids an item of $S'$. Every copy of a discarded item was removed
in the original selection or survived to a new stop. Thus
\cref{vd:initialloss}, the bound on forbidden neighborhoods and
\cref{vd:length} give
\[
 k(D\cap S)\le 8\eta N+\xi N/3+\xi N/3\le\xi N.
\]
At every retained split, flags, recorded edges and prohibitions along
the branch up to that split are unchanged. The proof of \cref{vd:paths}
uses only these data. It therefore gives the claimed walks for paths
in $S\setminus D\subseteq S'$.
\end{proof}

\section{A common order for sparse graphs}\label{wh:orders}

We seek a single vertex order that controls short paths in several
sparse graphs on the same vertex set. Taking the union can destroy
the relevant sparsity. For example, subdivide every edge of a clique
once and put the two halves of each edge in different graphs.
Each graph is a disjoint union of stars and isolated vertices, but contracting one half
of each edge in the union recovers the clique.

A \emph{depth-$r$ minor} of a graph is obtained by contracting
pairwise disjoint connected sets of radius at most $r$ and deleting
vertices and edges. Here each set must have a vertex at distance
at most $r$ from all its vertices within the set. A class has
\emph{polynomial expansion} if there is a polynomial $p$ such that
every depth-$r$ minor of each graph in the class has at most $p(r)$
times as many edges as vertices. For \emph{bounded expansion} the
function need only be finite for each $r$.

\begin{lemma}\label[lemma]{km:lem210}
For fixed $\ell,b$, the graphs in $\mathcal C_\ell$ containing no
$K_{b,b}$ as a subgraph have polynomial expansion.
\end{lemma}

\begin{proof}
By Dvo\v{r}\'ak and Norin~\cite{DN16}, a class has polynomial
expansion if, for some $\zeta>0$, every $n$-vertex subgraph of
every member has a balanced separator of size $O(n^{1-\zeta})$.
It suffices to consider induced subgraphs, since removing edges
preserves a separator. These still belong to $\mathcal C_\ell$
and exclude $K_{b,b}$. The K\H{o}v\'ari--S\'os--Tur\'an
theorem~\cite{KST54} bounds their number of edges by $O_b(n^{2-1/b})$.
For $n\ge2$, \cref{km:the28} now gives the required bound with
$\zeta=1/(2b)$. For $n\le1$ it is immediate.
\end{proof}

In a linear order, $v$ \emph{strongly reaches} $u$ within distance $t$ if
$u<v$ and some $v$--$u$ path of length at most $t$ has all internal vertices
later than $v$. Our version of Siebertz's ordering argument~\cite[Sections~2--4]{Sie26} needs
only one radius, but uses several graphs. We include the proof, with a
direct sampling argument for the cost of changing levels.

Fix positive integers $c,g,t$ and let $J$ be a graph in which
every depth-$(t-1)$ minor has at most $g$ times as many edges as
vertices. Put
\[
 m=1+2g(t-1),\qquad D=m+1,\qquad B=2gm .
\]
We use two operations on growing sets of vertices of $J$.

\begin{lemma}\label[lemma]{wh:closure}
As vertices are added to $T$, we can maintain a growing set $X$
containing $T$ with $|X|\le D|T|$ such that each vertex outside
$X$ can reach at most $B$ vertices of $X$ by paths of length at
most $t$ entering $X$ only at the last vertex.
\end{lemma}

\begin{proof}
Start with $X=\varnothing$. Add each new vertex of $T$ outside $X$
as a singleton part. Whenever a vertex outside $X$ can first enter $X$
in $2g$ distinct parts within distance $t$, choose one witnessing path per
part. Add their union, excluding their last vertices, as one new part.
Each such part has radius at most $t-1$ and at most $m$ vertices.
Each new part formed from paths touches at least $2g$ earlier
parts. Thus, if there are $a$ singleton insertions and $k$ path
insertions, contracting the parts gives $2gk\le g(a+k)$. Hence
$k\le a\le |T|$ and $|X|\le a+mk\le D|T|$. At termination a vertex
outside $X$ can first enter fewer than $2g$ parts, each of size at
most $m$.
\end{proof}

Call $X$ a \emph{closure} of $T$. A closed ball of radius $t$
consists of all vertices at distance at most $t$ from its center.
For the second operation put
\[
 p=\frac{1}{128cD(t+1)},\qquad M=\left\lceil(8B(t+1)/p)^2\right\rceil.
\]

\begin{lemma}\label[lemma]{wh:ball}
Let $T,F$ grow by arbitrary insertions. We can make additional
insertions into $F$ so that every closed ball of radius $t$ in
$J-F$ contains fewer than $M$ vertices of $T$. At every stage the
number of additional insertions is at most $|T|/(16c)$.
\end{lemma}

\begin{proof}
Whenever a ball violates the bound, fix paths within $J-F$ of
length at most $t$ from its center to $M$ distinct vertices of $T$
in the ball. For each path add $1/M$ to the charge of each of its
vertices, including both ends. Charges start at zero and persist.
Insert into $F$ every vertex whose charge reaches or exceeds one.
This includes the center. No charge exceeds two, since a step adds
at most one to any vertex and never charges vertices in $F$.

Fix a stage and all paths used so far. Sample each vertex of the
current $T$ independently with probability $p$ and form a closure
$X$ of the sample. Consider the $M$ paths of any one step. If
their center is in $X$, they all meet $X$. Otherwise the first
contacts of these paths with $X$ form a set of size at most $B$,
drawn from at most $tM$ vertices. A path meets $X$ exactly when
it meets this set.

If fewer than half the paths meet $X$, some set of at most $B$
contacts misses more than half the paths and all endpoints of
the missed paths escaped sampling. For each fixed set of contacts
these endpoints are specified in advance and are distinct.
A union bound gives probability at most
\[
 (1+tM)^B(1-p)^{M/2}\le \exp(-pM/4)\le\tfrac12,
\]
since $B\ln(1+tM)\le B\sqrt{tM}\le pM/4$.
Thus each step contributes at least $1/4$ in expectation to the
charge on $X$. The total expected charge there is at most
$2\mathbb E|X|\le2Dp|T|$. If $a$ steps have been taken, then
$a/4\le2Dp|T|$. Each step adds at most $t+1$ units of charge
overall, so at most $(t+1)a\le |T|/(16c)$ vertices have been
inserted by this rule. The sampling is only for the analysis.
\end{proof}

\begin{lemma}[Common order]\label[lemma]{wh:lem2}
Let $J_1,\ldots,J_c$ be graphs on the same nonempty vertex set, with $c\ge1$. Suppose every
depth-$(t-1)$ minor of each graph has at most $g$ times as many edges as
vertices, for positive integers $g,t$. In deterministic polynomial time
one can find one order in which, in each graph separately, every vertex
strongly reaches at most $\operatorname{poly}(c,t,g)$ vertices within
distance $t$. The polynomial is absolute.
\end{lemma}

\begin{proof}
Let $V$ be the common vertex set and $N=|V|$. Start with $A_N=V$
and all $A_j$ for $j<N$ empty. An insertion in $A_j$ is also made
in every higher level. Put $s=\lceil\log_2(8cD)\rceil$. For each graph,
independently maintaining its charges and closures for each level,
repeat the following operations until neither changes any set.
\begin{enumerate}
\item For $2\le j\le N$, apply \cref{wh:ball} with $T=A_j$ and
$F=A_{j-1}$.
\item For $1\le j<N$, use \cref{wh:closure} to maintain a closure of $A_{j-s}$ and include it
in $A_j$, taking $A_i=\varnothing$ for $i\le0$.
\end{enumerate}
All sets grow monotonically and each operation uses only shortest paths
and counting, so the computation takes polynomial time.
Write $x_j=|A_j|$. A vertex in $A_j\setminus A_{j-1}$ entered $A_j$ by
the first rule at level $j+1$ or the second rule at level $j$.
Summing their bounds over the $c$ graphs gives
\[
 x_j\le x_{j-1}+x_{j+1}/16+cD x_{j-s}\qquad(1\le j<N).
\]
Multiplying by $2^{N-j}$ and summing shows that
$W=\sum_{j=1}^N2^{N-j}x_j$ satisfies
$W\le N+(1/2+1/8+1/8)W$. Thus $x_1\le4N/2^{N-1}\le4$.

Fix one of the graphs $J$. Order the vertices $v$ by the least
$j$ with $v\in A_j$, breaking ties identically for all graphs.
For a vertex at level $j$, consider the endpoints it strongly
reaches. If $j>s+1$, those at levels at most $j-1-s$ are first
contacts with the closure of $A_{j-1-s}$ inside $A_{j-1}$, since
all internal vertices come later. In all cases there are at most $B$ such endpoints. For each remaining level $i\le j$, the witnessing paths lie
in $J-A_{i-1}$, so fewer than $M$ endpoints occur by the first rule or the
bound on $x_1$. This gives $B+(s+1)M$ in each graph.
\end{proof}

We use the same consequence of an order twice. For an ordered
graph let $W_j(v)$ be the set of vertices $u$ for which there is
a path of length at most $j$ from $v$ to $u$ having $u$ as its
minimum. Include the trivial path. If each vertex strongly reaches
at most $a$ vertices within distance $t$, then
\[
 |W_j(v)|\le(1+a)^j\qquad(0\le j\le t).
\]
Indeed, each successive strict minimum along a path is strongly
reached from the preceding one. The bound also holds if paths are
restricted to a family closed under taking subpaths and the bound
on strong reachability holds for that family.

\begin{lemma}\label[lemma]{wh:fewcolors}
Let $q\ge1$ and $t\ge 2^q$. Color an ordered graph so that each
vertex $v$ has a different color from every earlier vertex in
$W_t(v)$. In any connected subgraph using at most $q$ colors,
every simple path has fewer than $2^q$ vertices and the minimum
vertex is the only vertex of its color.
\end{lemma}

\begin{proof}
On any path of at most $2^q$ vertices the minimum has a unique
color, since every other vertex can reach it along the path.
Splitting at the minimum shows by induction that such a path
using $i$ colors has at most $1+2(2^{i-1}-1)=2^i-1$ vertices,
with the empty path as the base case. Thus a path on $2^q$
vertices is impossible, as is any longer path. Now take a simple
path from any vertex of the connected subgraph to its minimum.
The same argument proves the assertion about its color.
\end{proof}

\section{Weighted subgraph hitting for finite families}\label{sec:wh}

We allow colors on the input vertices and on the patterns. A copy
is an injection preserving colors and edges. We need this generality
because the color of a vertex in a recursive call will describe its
adjacencies to a few vertices outside the call.

\begin{lemma}[Colored subgraph hitting]\label[lemma]{wh:the1}
Fix $\ell\ge 5$, $b\ge 1$, a finite set of colors and a finite family of nonempty
patterns over these colors. Let $G\in\mathcal C_\ell$ have colors in this set. Suppose
that every induced subgraph of $G$ avoiding the family under color-preserving subgraph
embeddings is $K_{b,b}$-free as an ordinary graph. Then minimum-weight deletion to
avoid the family admits a deterministic PTAS for arbitrary nonnegative rational
weights.
\end{lemma}

To deduce \cref{km:the14}(i) for $\mathcal F$, use one color, take
$\ell=\max\{5,|V(H)|\}$, and choose $b$ so that $K_{b,b}$ contains a bipartite member
of $\mathcal F$. The promise passes to induced subgraphs. This matters because a
recursive list of colored patterns need not itself exclude $K_{b,b}$.

An empty family requires no deletion. Otherwise we induct on $q$,
the maximum number of vertices in a pattern. If $q=1$, we delete just the
vertices of the forbidden colors. Assume $q\ge2$.

By \cref{km:lem52} it suffices to give a residual routine. Indeed,
enumeration detects all forbidden copies in polynomial time and both
the target and the promise are hereditary. Take an instance
$(G,Z_0,\omega,f)$ as in \cref{km:def51} and put $n=|V(G)|$.
Return the empty deletion if $G$ already avoids all patterns.

Call the vertices of $U=Z_0\cup\{v:f_v>\delta/2\}$ \emph{anchors}
and put $R=V(G)\setminus U$. Since $w\cdot f\le2\omega$, we have
\[
 w(U)\le w(Z_0)+(2/\delta)w\cdot f\le C_U\omega,
 \qquad C_U=1+4/\delta .
\]
As $Z_0\subseteq U$, the graph $G[R]$ avoids the patterns and
contains no $K_{b,b}$.

Every forbidden copy therefore uses at most $q-1$ vertices of $R$.
This observation suggests a recursion. We cover parts of $R$ by
overlapping sets called \emph{cells}. Within a cell we use induction
to control which pieces of a forbidden copy can survive. To assemble
these pieces we must ensure that they use distinct vertices, even
for disconnected patterns. We do this by testing one small set of
colors at a time. For a fixed test the pieces lie in disjoint sets,
although the cells themselves may overlap.

Let $Z^*$ be an optimum deletion for the residual instance and put
$\gamma=\delta/8$. Unless we find a separating direction, our aim
is a deletion of weight at most
\[
 w(Z^*\setminus R)+(1+\gamma)^2w(Z^*\cap R)+\delta\omega/2.
\]
This suffices since $(1+\gamma)^2\le 1+\delta$. The two factors
pay for overlaps and for the recursive approximation. The additive
term pays for two sets of extra anchor deletions, each of weight
at most $\delta\omega/4$.

\subsection{Ordering the anchors}\label{wh:sec2}

We need one order for all the anchors, even though their union with
$R$ may be dense. We will cover almost all their weight by a constant
number of independent sets and order the sparse graphs they form
with $R$ simultaneously.

\begin{lemma}\label[lemma]{wh:lem3}
For fixed $0<\mu<1$ and integer $t\ge1$, in polynomial time we can
either return a separating direction or delete anchors of weight at most
$\mu w(U)$ and order the remaining graph with the following property.
Each vertex strongly reaches at most $\pi(t)$ earlier vertices by paths of
length at most $t$ lying in $R$ except possibly for one endpoint in $U$.
Here $\pi$ is a fixed polynomial depending only on $\ell,b,\delta,\mu$.
In the second case there is also no $K_{s,s}$ with one entire side in $R$,
for a fixed $s=s(b,\delta)$.
\end{lemma}

\begin{proof}
Choose $s$ with $s\delta /2-(b-1) \ge \delta /2$. A $K_{s,s}$ with one side in $R$
gives a separating direction, namely its indicator. A feasible deletion hits at least
$s-b+1$ of the $2s$ vertices and their fractional sum is at most $s(1 - \delta /2)$.
Test for these complete bipartite subgraphs by enumeration.

Every feasible remainder is $a$-colorable, meaning that it splits
into at most $a$ independent sets, for a constant $a=a(\ell,b)$.
Indeed, the depth-zero bound in \cref{km:lem210} gives a vertex of degree
less than $a$ in every nonempty induced subgraph for a suitable $a$.
Remove such vertices successively and color in reverse order.

Start with $A=U$. While $w(A)>\mu w(U)$, apply \cref{km:lem42} to
$G[A]$ with accuracy $\rho=\delta/(4a)$. If the resulting independent
set has weight at least $\rho w(A)$, set it aside and remove it from $A$.
Otherwise every independent set in $G[A]$ has weight below $2\rho w(A)$.
For every feasible deletion $Z$ this gives $w(A\setminus Z)\le
2a\rho w(A)=\delta w(A)/2$. Thus $g_v=w_v/w(A)$ on $A$ and zero
elsewhere is a separating direction, since
\[
 g\cdot(\mathbf1_Z-f)\ge 1-\delta/2-(1-\delta)=\delta/2 .
\]
Both kinds of directions use only indicators or normalized input
weights and meet the bit bound of \cref{km:def51}. If the loop finishes,
delete the remaining $A$. We have set aside at most
$c=O_{\ell,b,\delta}(1+\log(1/\mu))$ independent sets $U_i$.

If no vertices remain, use the empty order. Otherwise take $J_i=G[R\cup U_i]$, adding the other surviving anchors as isolates. Use a single
empty $U_{i}$ if no independent set was needed. Adding isolates preserves membership in
$\mathcal C_\ell$ since $\mathrm{sub}(K_\ell)$ is connected and has
an edge. A complete bipartite subgraph (a \emph{biclique}) cannot
meet $U_i$ on both sides. Thus any $K_{s,s}$ in $J_i$ would have
an entire side in $R$. Hence each $J_i$ excludes
$K_{s,s}$, and \cref{km:lem210} gives a common polynomial expansion bound independent
of $c$. Apply \cref{wh:lem2} to these graphs with the chosen $t$. Every path in the
assertion lies in one $J_i$, since at most one of its vertices is an anchor. Sum the
bounds over $i$.
\end{proof}

\subsection{Assigning vertices to cells}\label{wh:sec3}

Put $\mu=\delta/(4C_U)$ and $h=2^q$.
For an integer scale $r\ge 4h$ apply \cref{wh:lem3} with $t=12r$.
If this gives a direction, return it. Otherwise the preliminary deletion
costs at most $\delta\omega/4$. Continue to write $G,U$ for the
remaining graph and anchors. If $U$ is empty, the preliminary deletion suffices.

Use $W_j(v)$ for the order just obtained, restricting the paths
to those with at most one anchor, and then only as an endpoint.
This restriction is closed under taking subpaths. Write
$W_j^R(v)=W_j(v)\cap R$. The bound on successive minima gives
$|W_j(v)|\le(1+\pi(t))^j$ for $0\le j\le t$. We call $W_t(v)$
the \emph{scope} of $v$. All these sets can be found by path
enumeration.

Color $R$ greedily in increasing order, avoiding at $v$ the colors
of earlier vertices in $W^R_{6r}(v)$. This uses a constant number
of \emph{auxiliary colors}, separate from the input colors. For
each set $\alpha$ of at most $q$ auxiliary colors let $R_\alpha$
consist of the vertices of $R$ with these colors. By
\cref{wh:fewcolors} applied to $G[R]$, every simple path in
$G[R_\alpha]$ has fewer than $h=2^q$ vertices.

We will test for a forbidden copy separately for each $\alpha$. Within
a test the vertices assigned to different cells must be disjoint and
anticomplete. Across tests we want to pay as few times as possible
for deleting the same vertex. We adapt the ordered neighborhoods of
Siebertz~\cite[Section~6]{Sie26} to achieve both requirements.

Each anchor is deleted or retained. Assign integer \emph{heights}
$\lambda(v)\in\{0,\ldots,L\}$ to vertices of $R$, and height $L$ to
retained anchors, for $L\ge2$. Require
\[
 \lambda(x)\ge\lambda(v)-1
 \quad\text{if $v$ has a height and $x\in W_t^R(v)$.} \tag{$*$}
\]
Choose a threshold $1\le i<L$. Vertices of $R$ below height $i$ are
\emph{private}, the others \emph{active}. Each private vertex $z$
can serve as a center. Its cell must be computable from the heights
in its scope alone. In particular it cannot depend on which later
vertices are active.

The \emph{suffix} starting at $z$ consists of the vertices at least
$z$ in the order. For a private $z$, temporarily remove from $G[R]$ the active vertices
earlier than $z$. Let $Y_z$ consist of those $y$ whose closed radius-$2r$
ball in this graph has minimum $z$. Every private $y$ belongs to
some $Y_z$. Start at $z=y$ and replace $z$ by the minimum of this
ball until it no longer changes. Each replacement is private and
can only restore vertices to the graph, so the new center stays within distance
$2r$ of $y$.

Write $d_z(x)$ for the distance to $Y_z$ in the subgraph of $G[R]$
on vertices at least $z$, or $\infty$ if unreachable or $x<z$.
Give each auxiliary color a radius in $\{0,\ldots,r-h\}$ and let
$a_z$ denote the radius of the color of $z$.
For each $\alpha$, process the private centers $z$ in increasing order.
In the subgraph of $G[R_\alpha]$ on vertices at least $z$, the center
\emph{offers} every component containing some $x$ with $d_z(x)\le a_z$.
Assign each vertex of $R_\alpha$ to the first center offering it, leaving it \emph{unassigned} if there is no offer. Write $D_{z,\alpha}$
for the vertices assigned to $z$ and define its \emph{cell} by
\[
 D_z=\bigcup_\alpha D_{z,\alpha}.
\]
A deletion is charged once per cell, regardless of how many tests
use it.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \i in {0,1}{
 \begin{scope}[shift={({6.4*\i},0)}]
 \draw[black!55] (0,0)--(1.25,0) (3.5,0)--(4.75,0);
 \draw[black!55,densely dotted] (1.25,0)--(3.5,0);
 \foreach \x/\lab in {0/z_0,1.25/z_1,3.5/y,4.75/x}{
  \fill[black!55] (\x,0) circle(2pt);
  \node[above=2pt] at (\x,0) {$\lab$};
 }
 \end{scope}
}
\draw[inkblue,very thick] (3.5,0)--(4.75,0);
\foreach \x in {3.5,4.75}{\fill[inkblue] (\x,0) circle(3pt);}
\fill[inkgreen] (11.15,0) circle(3pt);
\draw[inkblue,->] (4.75,-.08) to[bend left=17] node[below]{assigned to $z_0$} (0,-.08);
\draw[inkgreen,->] (11.15,-.08) to[bend left=21] node[below]{assigned to $z_1$} (7.65,-.08);
\end{tikzpicture}
\caption{An increasing path of length $2r+1$ with first vertices
$z_0,z_1$ and last vertices $y,x$. All vertices are private and all
$a_z=0$. The colors are distinct. We have $y\in Y_{z_0}$ and
$x\in Y_{z_1}$. With the colors of $y,x$ (left), $z_0$ offers their
whole component. With just the color of $x$ (right), $z_1$ offers $x$
first. Thus $x$ belongs to both cells, but has only one assignment
in each test.}
\label{fig:cells}
\end{figure}

As \cref{fig:cells} illustrates, one vertex can belong to more
than one cell. Within each test, however, the assignment has the
following separation property.

\begin{lemma}[Cell boundaries]\label[lemma]{wh:lem5}
For each $\alpha$, every unassigned vertex of $R_\alpha$ is active.
All neighbors of $D_{z,\alpha}$ outside it in $R_\alpha$ or among
retained anchors are earlier members of $W_t(z)$, and those in
$R_\alpha$ are unassigned. Knowing which vertices of $R$ in the
scope of $z$ are private suffices to determine all $D_{z,\alpha}$.
The corresponding information in the scope of $v\in R_\alpha$
determines whether $v$ is unassigned.
\end{lemma}

\begin{proof}
Every private $v\in R_\alpha$ belongs to some $Y_z$, so it receives
an offer. As the suffixes shrink, components can split but cannot merge.
Thus each $D_{z,\alpha}$ is a union of whole components at $z$. Any
outside neighbor in $R_\alpha$ is earlier than $z$ and unassigned,
since any offer to it would also have covered its neighbor in $D_{z,\alpha}$.

Every offered $v$ satisfies $d_z(v)\le a_z+h\le r$ by the path bound.
It follows that $z\in W^R_{3r}(v)$, by going via $Y_z$. A retained anchor
$u$ adjacent to $v$ cannot be later than $z$, since then $z\in W^R_{3r+1}(u)$
and $(*)$ would give $\lambda(z)\ge L-1$. Every earlier neighbor in
the statement belongs to $W_{3r+1}(z)$ by the same path.

To compute $Y_z$, we need consider only vertices $y$ within distance
$2r$ of $z$ in the suffix starting at $z$. Indeed, a shortest path
from $y\in Y_z$ to the minimum of its ball stays in that suffix. Such a candidate $y$ fails the minimum test exactly when a path of
length at most $2r$ from $y$ first leaves this suffix at a private vertex.
Every possible first exit lies in $W^R_{4r}(z)$, by concatenating paths
and erasing repetitions. Hence the private vertices in $W^R_{4r}(z)$ determine all offers at $z$.
All centers offering $v$ lie in $W^R_{3r}(v)$, so their offers are determined
in $W^R_{7r}(v)$. To decide if $z$ receives $v$ it suffices to check earlier
offers. Their centers $u<z$ lie in $W^R_{6r}(z)$ by concatenating through
$v$, and $W^R_{4r}(u)\subseteq W^R_{10r}(z)$. This proves both locality claims.
\end{proof}

\subsection{The cost of overlapping cells}

Fix the heights. Each deletion in $R$ may cost us once if the
vertex is active and once in every cell containing it. We bound
the expected number of charges by choosing the threshold and
the radii at random.

For $x\in R$ and threshold $i$, a \emph{candidate} is a private
center $z$ with $d_z(x)\le r$. Only candidates can receive $x$.
All lie in $W^R_{3r}(x)$ and have distinct colors, since for
$u<z$ in this set we have $u\in W^R_{6r}(z)$. Call $i$
\emph{exceptional} for $x$ if some candidate has height $i-1$.
As $W^R_{3r}(x)$ is independent of $i$, the number of exceptional
thresholds and the number of candidates at any threshold are both
at most $\kappa=(1+\pi(12r))^{3r}$. For the other thresholds we
need a bound polynomial in $r$.

\begin{lemma}\label[lemma]{wh:candidates}
At a nonexceptional threshold for $x$, an active $x$ has no
candidates and a private $x$ has at most $\kappa_0=1+2r\pi(12r)$.
\end{lemma}

\begin{proof}
Suppose $z$ is a candidate. A path of length at most $r$ from
$x$ to a witness $y\in Y_z$ in the suffix starting at $z$,
followed by a path of length at most $2r$ in this suffix from
$y$ to $z$, uses only private vertices. Indeed, $z$ belongs to
the scope of each vertex of this walk, so $(*)$ and
$\lambda(z)\le i-2$ give the claim. In particular $x$ is private.
Write $B_j(v)$ for the closed ball of radius $j$ in the graph on
private vertices. We have
\[
 z=\min B_{2r}(y)\quad\text{for some }y\in B_r(x).
\]
Restricting to private vertices preserved the witnessing paths and
could only shrink the ball.

Put $z_0=\min B_r(x)$. Every such $z$ is at most $z_0$, since
$z_0\in B_{2r}(y)$. If $z<z_0$, follow a shortest path from $y$ to $z$
until its first vertex $w<z_0$, at distance $j$ from $y$.
Follow shortest paths from $z_0$ to $x$ and from $x$ to $y$, both
inside $B_r(x)$, then this prefix to $w$. The walk has length at
most $4r$. After removing repetitions all internal vertices are later
than $z_0$, so $z_0$ strongly reaches $w$. Moreover $z=\min B_{2r-j}(w)$, since this
ball contains $z$ and is contained in $B_{2r}(y)$. Thus there are at
most $\kappa_0$ candidates, one for $z_0$ and at most one per pair $(w,j)$.
\end{proof}

\begin{lemma}[Expected cost]\label[lemma]{wh:lem4}
We can fix $r,L$ and a constant-size distribution on thresholds and radii,
independent of the heights, such that for every assignment satisfying $(*)$
and every $x\in R$,
\[
 \mathbb E\left[\mathbf1_{\{\lambda(x)\ge i\}}+|\{z:x\in D_z\}|\right]\le1+\gamma.
\]
\end{lemma}

\begin{proof}
Choose a rational $0<\theta<1$ with $\theta^{-h}\le1+\gamma/4$.
Independently for each auxiliary color choose a radius with
$\Pr(a_z\ge j)=\theta^j$ for $0\le j\le r-h$. Thus all vertices
of one color use the same radius.

Fix the heights, $x\in R$ and a nonexceptional threshold $i$.
If $x$ is active it is charged exactly once by \cref{wh:candidates}.
Otherwise inspect its candidates in increasing order. Stop at the
first $z$ with $a_z\ge d_z(x)$. This center offers $x$ in every
test containing $x$, even if $z$ itself lies outside $R_\alpha$.
Hence no later center receives $x$. By the path bound in the proof
of \cref{wh:lem5}, any center receiving $x$ has $d_z(x)\le a_z+h$.

Let $I_z$ be the event that we inspect $z$, and $T_z$ the event
that we stop there. The candidate order and distances are fixed
before sampling. Since earlier candidates have colors distinct
from that of $z$, the event $I_z$ is independent of $a_z$. Thus
\[
\begin{aligned}
 \Pr(x\in D_z)
 &\le \Pr(I_z)\Pr\bigl(a_z\ge\max\{0,d_z(x)-h\}\bigr)\\
 &\le
 \begin{cases}
 \theta^{-h}\Pr(T_z), & d_z(x)\le r-h,\\
 \theta^{r-2h}\Pr(I_z), & d_z(x)> r-h.
 \end{cases}
\end{aligned}
\]
In the first case $\Pr(T_z)=\Pr(I_z)\theta^{d_z(x)}$.
The second case accounts for truncation of the radii.
The $T_z$ are disjoint and there are at most $\kappa_0$ candidates
by \cref{wh:candidates}. Summing over centers bounds the expected
charge by $\theta^{-h}+\kappa_0\theta^{r-2h}$. This argument counts
a center just once, however many tests assign $x$ to it.

Choose $r\ge4h$ so that $\kappa_0\theta^{r-2h}\le\gamma/4$.
This is possible before constructing the order since the polynomial
$\pi$ in \cref{wh:lem3} is uniform in the radius. Now take
$L-1\ge2\kappa^2/\gamma$ and choose $i$ independently and uniformly
from $\{1,\ldots,L-1\}$. At most $\kappa$ thresholds are exceptional,
each with charge at most $1+\kappa$. Thus the expectation is at most
\[
 1+\gamma/2+\kappa^2/(L-1)\le1+\gamma .
\]
The number of colors and the ranges of $i$ and the radii are constant,
so we can enumerate the support of this distribution.
\end{proof}

\subsection{The search graph and the cost of visibility}\label{wh:sec4}

We fix $r,L$ as in \cref{wh:lem4} and enumerate all thresholds and radii.
For each choice the search optimizes the heights, requiring every
vertex of positive height to be visible. Thus an invisible anchor is
deleted and an invisible vertex of $R$ has height zero. These are
the \emph{default decisions}. Each active vertex carries a bit specifying
whether we delete it at its own cost. It remains active for connectivity
even if deleted. A private vertex has no such bit. Its deletion is
decided inside cells.

To check all height and cell decisions locally, for each vertex $v$ take the connected set
\[
B_{v} = \{v\} \cup \{x \in R: v \in W_{t}(x)\}
\]
and let $J$ be their touching graph. The witnessing path from $x$ to its minimum $v$
stays in $B_{v}$, so the radius is at most $t$. Vertices of $R$ belong to a bounded
number of sets and each anchor belongs only to its own. By \cref{km:lem21}, $J \in
\mathcal{C}_{\ell}$. It contains every original edge. For $z\in R$, its scope is a clique since its sets all contain $z$. For an anchor $u$ and
$x\in W_t^R(u)$ the pair $ux$ is an edge of $J$, since the first vertex after $u$ on
the witnessing path belongs to $B_{x}$. Hence every propagation inequality $(*)$ is a
local test, using only pairs for anchors.

The algorithm does not know $Z^*$. To bound its cost, we exhibit
one selection and a set of decisions that it can reproduce. We
call these choices the \emph{comparison}. Our first task is to find
a sparse induced subgraph of $J$ that contains every vertex that
might need positive height in this comparison.

\begin{lemma}\label[lemma]{wh:sparse}
For $S=R\cup(U\setminus Z^*)$, the graph $J[S]$ belongs to a
class of bounded expansion depending only on the fixed parameters.
In particular, it is $d$-degenerate for a constant $d$.
\end{lemma}

\begin{proof}
The graph $G[S]$ excludes $K_{s+b,s+b}$, with $s$ as in
\cref{wh:lem3}. Indeed, such a biclique either has at least $s$
vertices of $R$ on one side or contains $K_{b,b}$ among surviving
anchors. The first case contradicts \cref{wh:lem3} and the second
contradicts the promise for the graph remaining after deleting $Z^*$.

For $v\in S$, the set $B_v$ lies in $S$.
Give every vertex of $G[S]$ as many independent copies as there are sets indexed by $S$
containing it. Let $c_0$ bound this number. By \cref{km:lem23} the independent
expansion still belongs to $\mathcal{C}_{\ell}$ and excludes $K_{c_0(s+b),c_0(s+b)}$
since the two sides project to disjoint sets. Distinct sets can now use disjoint
copies. Contacts across an edge survive. If two sets share a vertex,
at least one is nonsingleton since they contain their distinct indices.
A neighbor of the shared vertex in that set gives an edge between
the two sets of copies. Thus $J[S]$ is a depth-$t$ minor of this
expansion. Lifting a path of length at most $a$ through the contracted
sets costs at most $a$ crossing edges, $2t$ steps per set before the
last, and $t$ steps in the last, starting at the first center.
Hence depth-$a$ minors of $J[S]$ are depth-$(2at+a+t)$ minors of
the expansion. Apply \cref{km:lem210}, using depth zero for degeneracy.

\end{proof}

To set multiplicities, charge each vertex for the anchors that
could force it to have positive height through $(*)$.
From each vertex $v$ draw arcs to all earlier vertices in $W_t^R(v)$. For an anchor
$u$ let $P(u)$ contain $u$ and all vertices reachable by at most $L$ arcs. Its size is
bounded by a constant $c_{L}$ because the outdegree is bounded. Set
\[
m(x) = \sum_{u\colon x\in P(u)} w_{u},\qquad M = \sum_{x} m(x) \le c_{L}C_{U}\omega .
\]
Since $U\ne\varnothing$, we have $M>0$. Use integer multiplicities
\[
k_{x} = \max \{1,\lceil n\,m(x)/M\rceil \},\qquad N = \sum_{x} k_{x} \le 2n.
\]
Apply \cref{vd:lem32} to $J$ with parameters $d,h$ and a rational
$0<\xi<1$ satisfying $2\xi c_L C_U\le\delta/4$. For the comparison
choose the selection and set $D$ guaranteed for $S$. Thus
$k(D\cap S)\le\xi N$ and every vertex of $S\setminus D$ is visible.
Use the default decisions throughout $D$.

Delete every anchor in $Z^*$ and every other anchor $u$ for which
$P(u)\cap D\ne\varnothing$. For these other anchors $P(u)\subseteq S$,
so their total weight is at most
\[
 \sum_{x\in D\cap S}m(x)
 \le (M/n) k(D\cap S)\le 2\xi M\le\delta\omega/4 .
\]
Give each vertex of $R$ the largest positive height $L - j$ offered by any remaining
anchor along a directed path of $j$ arcs, or zero if none. Every vertex of positive height is visible, since the relevant
$P(u)$ avoids $D$. Appending one arc proves $(*)$. This assignment is fixed before choosing the threshold or
any radius. In particular a vertex of $R$ can lose visibility without requiring a
deletion at its actual weight.

\subsection{Solving a cell by recursion}\label{wh:sec5-2}

Fix a private center $z$. We pay for a single deletion in $D_z$,
shared by all color sets $\alpha$. Call the earlier vertices of
$W_t(z)$ its \emph{slots}, numbered in order. Label each $v\in D_z$
by its input color, the sets $\alpha$ for which $v\in D_{z,\alpha}$,
and the set of slot indices at which it has a neighbor in $G$.
A \emph{record} is a nonempty graph on at most $q-1$ vertices with
these labels. It is realized if it embeds in the remaining part of
$G[D_z]$ preserving labels and edges. We allow disconnected records
and isolated vertices. Both the label set and the set of possible
records up to isomorphism have constant size.

\begin{lemma}[Deletion inside a cell]\label[lemma]{wh:cell}
Given a list of allowed records, we can in polynomial time delete
vertices of $D_z$ so that every realized record is allowed. The cost
is at most $1+\gamma$ times the minimum for this list. Only decisions in $W_t(z)$ are needed.
\end{lemma}

\begin{proof}
Use the labels as colors and forbid exactly the records outside
the list. Apply induction with order bound $q-1$ and accuracy
$\gamma$ to $G[D_z]$. This graph belongs to $\mathcal C_\ell$ and
is already $K_{b,b}$-free since $D_z\subseteq R$, so the promise holds
for every list. By \cref{wh:lem5} the scope determines all memberships.
The neighbors in the slots are read directly from $G$.
\end{proof}

Thus a cell has a constant number of choices, each with a known cost.
The list may overestimate what remains after the recursive deletion.
The \emph{comparison list} consists of exactly the records realized after deleting
$Z^*\cap D_z$. The resulting cost is at most $(1+\gamma)w(Z^*\cap D_z)$.

\subsection{Testing for a forbidden copy}\label{wh:sec6}

The \emph{main vertices} are the retained anchors and the active
vertices. Write $A$ for their set. For each set $\alpha$ of at most
$q$ auxiliary colors, including the empty set, we use one bit per
vertex of $R$ to indicate that it belongs to $R_\alpha$ and is
unassigned in this test. By \cref{wh:lem5} these bits can be checked
in each vertex's scope. All are zero at a private vertex. A main
vertex is \emph{available} for $\alpha$ if it is a retained anchor or
if its unassigned bit is one and its deletion bit is zero.

Fix $\alpha$ and a forbidden pattern $F$. Call the vertices of $F$ its \emph{positions}. We assemble a copy from the following
local contributions, using each main vertex, edge or cell for at most
one contribution of its corresponding kind. Every mapping to main
vertices uses available vertices, preserves input colors and is injective.

\begin{enumerate}
\item A vertex can realize one position of $F$, even an isolated one.
\item An edge of $G$ on main vertices can realize one edge of $F$.
\item A cell at $z$ can realize a nonempty set $B\subseteq V(F)$
of at most $q-1$ positions and all edges incident with $B$.
Choose one allowed record on $B$ containing the edges of $F[B]$,
with the required input colors and membership in $D_{z,\alpha}$
at every position. Map the neighbors of $B$ outside $B$ to main
slots of $z$. For each required edge from $x\in B$ to such a neighbor,
its slot number must occur in the label of $x$.
\end{enumerate}

In a test a record supplies a distinct formal image for each position
in $B$, private to this occurrence of the record. We require only
that the record be allowed. It need not be realized after the recursive
deletion. The contributions must agree on shared positions and together
be injective. The test succeeds if they cover every position and edge
of $F$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
 ordinary/.style={circle,draw=inkblue,fill=inkblue!7,minimum size=6mm,inner sep=1pt},
 piece/.style={circle,draw=inkgreen,fill=inkgreen!7,minimum size=6mm,inner sep=1pt}]
\node[ordinary] (u) at (0,0) {$u$};
\node[ordinary] (v) at (2.6,0) {$v$};
\node[piece] (x) at (0,1.6) {$x$};
\node[piece] (y) at (2.6,1.6) {$y$};
\draw[thick] (x)--(u)--(v)--(y);
\draw[inkgreen,rounded corners=3pt,dashed] (-.6,1.10) rectangle (3.2,2.10);
\node[text=inkgreen] at (1.3,1.6) {$D_{z,\alpha}$};
\draw[->,thick] (4,.8) -- (5.2,.8);
\node[ordinary] (u2) at (6.6,0) {$u$};
\node[ordinary] (v2) at (9.2,0) {$v$};
\node[piece] (x2) at (6.6,1.6) {$x$};
\node[piece] (y2) at (9.2,1.6) {$y$};
\draw[inkgreen,rounded corners=3pt,dashed] (6,1.10) rectangle (9.8,2.10);
\node[text=inkgreen] at (7.9,1.6) {record};
\draw[thick] (u2)--(v2);
\draw[inkgreen,thick,dashed] (u2)--node[left=2pt]{slot $1$}(x2)
 (y2)--node[right=2pt]{slot $2$}(v2);
\end{tikzpicture}
\caption{For the path $xuvy$, one record must supply distinct neighbors
of $u$ and $v$ in the cell. Two one-vertex records could use the same
neighbor twice. The edge $uv$ is tested directly in $G$.}
\label{wh:figports}
\end{figure}

As in \cref{wh:figports}, the use of a single record per cell
ensures distinct images even for disconnected pieces.
We reject a solution if any test succeeds. Allowed records may
overestimate the possibilities in a cell, so the two directions
of this test have different hypotheses.

\begin{lemma}\label[lemma]{wh:test}
If no test succeeds, the union of the deletions is feasible.
For the comparison, no test succeeds when the active deletion
bits indicate membership in $Z^*$ and the cells use the comparison
lists.
\end{lemma}

\begin{proof}
A copy surviving the union of all deletions uses a retained
anchor since $G[R]$ avoids the patterns. Take $\alpha$ to consist
of its auxiliary colors in $R$. At each center $z$, take the
positions mapped into $D_{z,\alpha}$. There are at most $q-1$ of
them, and if nonempty they give a realized, hence allowed, record.
By \cref{wh:lem5}, their neighbors in the copy outside $D_{z,\alpha}$
use available slots. The remaining positions and edges give the
main contributions, so the test succeeds.

Conversely, a successful test for the comparison would give a copy
in the original graph outside $Z^*$. Indeed, every available vertex
avoids $Z^*$, and every chosen record can be realized in
$D_z\setminus Z^*$, using its labels to recover the edges to the
slots. For the given $\alpha$, the images lie in the pairwise
disjoint sets $D_{z,\alpha}$ and avoid all available vertices.
Thus the combined map is injective, a contradiction.
\end{proof}

\subsection{Dynamic programming on the search tree}\label{wh:tables}

Our goal is to minimize the total cost subject to the failure of
every test. Guess a second auxiliary color on each main vertex.
For each set $\beta$ of at most $q$ such colors let $K=J[A_\beta]$,
where $A_\beta$ consists of the main vertices with these colors.
Run the tests above with main images restricted to $A_\beta$,
allowing records also when $\beta$ is empty.
Every successful test uses at most $q$ main vertices, so it suffices
to do this for all $\beta$. We use all edges of $K$ for connectivity,
but only edges of $G$ can realize pattern edges.

For each $\beta$ guess depths $1,\dots,q$ on $K$. Require for every
$j$ that each component on vertices of depth at least $j$ contain at
most one vertex of depth $j$. Call these the \emph{level-$j$ components}.
On a path the minimum depth occurs just once, since otherwise
the corresponding component violates the condition. Splitting at
this vertex gives at most $2^q-1$ vertices by induction.

\begin{lemma}\label[lemma]{wh:names}
Under the depth condition, a level-$j$ component has at most one
neighbor of any given depth $i<j$.
\end{lemma}

\begin{proof}
Two distinct neighbors of depth $i$ would be connected through
the component by a path of minimum depth $i$, a contradiction.
\end{proof}

Thus in a level-$j$ component we may use $1,\ldots,j-1$ as names
for these neighbors and $j$ for its own vertex of depth $j$, when
present. These names also work in any subgraph of $K$.

A constant palette suffices for the comparison. Indeed, $J[S]$
has bounded expansion by \cref{wh:sparse}. If $S$ is nonempty,
use \cref{wh:lem2} for this one graph at radius $2^q$ and color
it greedily in order, avoiding the colors of earlier vertices in
$W_{2^q}(v)$ computed in $J[S]$. The bound on successive minima
gives a constant number of colors. Restrict the coloring to
$A\subseteq S\setminus D$. By \cref{wh:fewcolors}, the minimum of
each component of $K$ has a unique color in it. Give this vertex
depth one and recurse on the remaining components, increasing depth
by one at each step. Each step eliminates a color, so $q$ depths
suffice. If $S$ is empty there are no depths to assign.

Fix the threshold, the radii and, for the moment, a selection.
Break the selection into chains starting at the root or a child of a
split and ending at the first split or leaf, inclusive. The
\emph{boundary} of a chain consists of all promotions on the path
from the root through its end, together with the group if it ends at
a leaf. It has size $O(\log n)$.

Associate with each operation the set $Q$ of vertices whose decisions
it reads. Use one operation per vertex for its cost and contribution,
one per host edge for connectivity and its possible contribution, and
one per inequality $(*)$ on the corresponding pair. For each $v\in R$
check its unassigned bits and process its potential cell on
$Q=W_t(v)$. Check the bits even if $v$ is active, in which case there
is no cell to process. Each $Q$ is a nonempty clique of $J$. In
particular, an inequality for an anchor uses just a pair. The graph, weights and order are fixed data.
A cell may use these data for vertices outside its scope without
reading their decisions.

By \cref{km:lem32} the calls whose remaining sets meet $Q$ form
a single path from the root. Assign the operation to the chain
containing the last call on this path. Equivalently, pass it down
as long as some selected child meets $Q$. At a split at most one
child can do so. Thus each operation has exactly one location, which
can be determined on that chain without looking inside any child
of its final split.

At this location every member of $Q$ is on the boundary or has
been discarded. Indeed, any promotion or group containing a member
of $Q$ must lie on the same path. Enforce the default decisions
on invisible vertices. Visibility is known here since later calls
cannot forbid a vertex already promoted. A discarded center is
private and still has a cell computation, possibly with promoted
vertices among its slots.

Process chains bottom up. At a split, join the results from its
children one at a time on the common boundary of ancestor promotions.
Then perform the chain's operations in a fixed order. Finally
\emph{forget} the vertices added to the boundary on this chain,
one at a time. This leaves the boundary of the preceding split,
or the empty set at the root. Every operation reading the decision
of a vertex being forgotten has already been performed. Its clique
met the remaining set when that vertex was promoted or grouped,
so the operation belongs to this chain or a descendant.

For each $\beta$ the \emph{processed graph} consists of the
vertices of $K$ on the boundary or already forgotten, with all
edges inserted so far. We insert each host edge of $K$ at its
local operation. When processing a cell we also insert the clique
on its slots in $K$. These edges belong to $K$ since the slots
lie in one scope. A slot edge inserted here serves only to establish
connectivity. Its host edge operation handles any contribution to
a test.

A \emph{partial embedding} for a test $(F,\alpha,\beta)$ is a
collection of compatible contributions as in \cref{wh:sec6}, possibly
covering only some positions and edges of $F$. An \emph{entry}
lists the positions and edges covered. At each covered position
it records either a name for its main image or a mark indicating
an \emph{interior} image. An interior mark records that the image is private
to this partial embedding and cannot be used by another contribution.
A \emph{summary} is a set of entries.

The state at the current boundary stores the following information.
\begin{enumerate}
\item For each boundary vertex store its height or anchor decision,
the deletion and unassigned bits, its second color and its depths
for all relevant $\beta$, whenever applicable.
\item For each $\beta,j$ partition the boundary vertices of $K$
of depth at least $j$ by their level-$j$ components in the processed
graph. In each part store the number of forgotten vertices of depth
$j$ in that component. Reject if this count plus the number of
boundary vertices of depth $j$ in the part exceeds one.
\item For each test $(F,\alpha,\beta)$ store one summary per part
at each level, using the names for that part, and one additional
summary without names.
\end{enumerate}
We keep a minimum-cost realization of each state. A summary must
represent \emph{all} partial embeddings obtainable from the operations
assigned to it. In particular, we never minimize over entries of a
summary, since even one successful embedding rules out a solution.

Initially each partition consists of singletons, all counts are
zero, and each summary contains just the empty entry. At a join
we try all pairs of states agreeing on the boundary decisions, add
the two costs and take the transitive closure of the two equivalence
relations at every level. Edge insertions likewise merge the parts
of their endpoints at levels containing both. For each resulting
part, add the counts and combine the summaries of its constituent
parts. Use each constituent once, even if it meets several parts
on the other side. The two children share only the boundary, so
their forgotten vertices are disjoint. Check the depth condition
after every merge, counting each shared boundary vertex just once.
At joins combine the two summaries without names as well.

To combine two summaries, take the unions of all compatible pairs
of entries. A pair is compatible if every common position has the
same name in both entries and every common name denotes the same
position. In particular, an interior mark at a position prevents
the other entry from using that position.

At a local operation enforce the relevant constraints. Charge a
deleted anchor or an active deletion bit at the corresponding
vertex operation. For a private center choose one list of allowed
records, charge its recursive deletion once and use that same list
in every test. At each vertex, edge or cell operation form the set
of entries of all possible contributions to each test, including
the empty contribution. Positions in a record are interior from
the outset. Combine this set with a single summary as follows.
For a vertex in $K$ use its part at its own depth. For an edge
in $K$ use the part of its deeper endpoint at that endpoint's
depth, after inserting the edge. For a cell
use the greatest depth among \emph{all} its slots in $K$, whether
or not the contribution uses them. In each case the vertices
form a clique and have distinct depths, so the deepest vertex
determines the part and all the other vertices have names there.
A cell with no slots in $K$ uses the summary without names.
A vertex or edge outside $K$ has only the empty contribution.

When forgetting a vertex, consider each $\beta$ for which it
belongs to $K$. Note its containing parts at all levels before
removing it. Increment the count in its part at its own depth.
Remove it from all the partitions, retaining the connections between
the other vertices in each part. A component
\emph{closes} when its last boundary vertex is forgotten.
Process simultaneous closures in decreasing order of level.
When a level-$j$ component closes, replace each occurrence of
name $j$ in its summary by an interior mark. Combine its summary with that of
the containing part at level $j-1$, identified using the departing
vertex, or with the summary without names if $j=1$. At the root
all components have closed. Reject if any entry covers every
position and edge of its test.

The counts check the depth condition throughout. Forgetting transfers
one vertex from the boundary to the count at its own level, so it
preserves the total. A closed component can never acquire a new edge,
since all its vertices have been forgotten. Thus any violation in
the final graph is detected by the time the component closes.

\begin{lemma}[Partial embeddings]\label[lemma]{wh:invariant}
For fixed decisions satisfying the depth conditions, each summary
contains exactly the entries obtainable from the contributions
assigned to it so far. The final check therefore rejects exactly
when some test succeeds.
\end{lemma}

\begin{proof}
Fix a test. A reference to name $i$ in a level-$j$ part, $j\ge i$,
denotes a vertex of depth $i$ in the containing level-$i$ component.
For a vertex contribution this is immediate. For an edge or cell
contribution it holds because we first insert the edge or slot
clique. It persists as parts merge and as summaries
pass to lower levels. Thus when we combine summaries in a level-$j$
part, two occurrences of name $i$ refer to the same vertex by the
depth condition. Different names always refer to different vertices.

Forgetting a vertex removes it from the boundary. It remains in the
processed graph. In particular, if a vertex of depth $i$ is forgotten
while its level-$i$ component still meets the boundary, references
to it from different pieces may still have to be compared. For example, suppose $u,v,w$ form a path of depths $2,1,2$
and $v$ is forgotten first. The two edge contributions may still
lie in separate level-two summaries. They must agree on the position
of $v$ when they meet. We therefore retain name $i$ until the
level-$i$ component closes.

At closure all higher-level components inside it have already closed,
including those closing at the same forget operation. Thus every
reference to its depth-$i$ vertex has reached its summary. No future
edge can enter the closed component, and no future operation can
read the vertex's decision or use it as a main image. Replacing its
name by an interior mark is now safe. The other interior marks come
from records, whose formal images are private to one contribution.
Hence opposite sides of a merge cannot share an interior image.

Induct on the operations. Initially only the empty partial embedding
is possible. At a merge, any partial embedding on the union restricts
to two entries agreeing on shared positions and names. Conversely,
by the preceding observations any compatible pair gives an injection
on the union, with exactly the indicated positions and edges covered.
A single local operation is the special case in which one side
consists of its possible contributions. Closures preserve the
invariant by the name argument above. At the root
all contributions have reached the summary without names, where
a full entry is precisely a successful test.
\end{proof}

At a split $s$ we filter the partitions, including those obtained at
partial joins. For each $\beta$ and level $j$ enumerate the edge
subsets of $L_s$ from \cref{vd:lem32}. For each subset take its connected components,
restrict them to the relevant boundary vertices and add missing
vertices as singletons. Keep a state only if its computed partition
is on this list. These tests discard states and never create connections.

To see why the comparison survives, fix one level and one part.
Join a representative to each other boundary vertex in this part
by a simple path in the processed component. Each path has length
less than $2^q$ by the depth condition on $K$. Its vertices
lie in $S\setminus D$ and are either ancestor promotions or items
in $R_s$. By \cref{vd:lem32} replace each path by a walk in $L_s$
using only vertices of that path. Keep just the edges of these
walks over all parts. The walks connect the vertices in each part
and are vertex-disjoint across parts. Hence this edge subset gives exactly
the required partition. At a leaf require the main vertices on the
boundary to induce a $d$-degenerate subgraph of $J$ and use its
edges in place of $L_s$. This works because every processed vertex
there is on the boundary and the comparison lies in $S$.

Forgetting restricts the partition to the smaller boundary. Paths
through forgotten vertices still count. When a chain returns to
its parent split $p$, we apply the filter for $p$ afresh. The
boundary now consists of promotions in $A_p$, and every other
processed main vertex came from the child of $p$ that began the
chain, hence belongs to $R_p$. The same path argument at $p$
therefore preserves the comparison. This uses the actual paths in
the processed graph. An arbitrary edge subset of a descendant's
graph need not give a partition on the parent's list.

Finally, consider two realizations of the same state at the same
table location, with the same threshold, radii and path to the
incoming call. If a chain starts at $x$, its subtree processes
exactly the operations whose cliques meet $V_x$,
regardless of the selection inside it. At an intermediate step the
processed children and operations are fixed as well. Thus the same operations
remain in both cases. They can read earlier decisions only on the
boundary. Joins, filters and forget operations use only these decisions,
the partitions, the counts and the full summaries. Any continuation
of one realization therefore works for the other with the same
additional charges. We can keep just the cheaper realization. This argument applies even when
the two realizations delete different vertices inside cells, since
we charge each cell separately and take the union only at the end.
Store the choices attaining each minimum to recover the deletions.

\subsection{Running time and approximation guarantee}\label{wh:sec7}

Each filter uses $O(\log n)$ edges and therefore allows only
$2^{O(\log n)}$ partitions. The number of tests and levels is
constant. Each part has only constantly many possible summaries
and counts, and each boundary vertex has only constantly many
decisions. Since the boundary has size $O(\log n)$, the number
of states is polynomial. Between a join and the first forget
operation, the edge insertions are determined by the boundary
decisions and the fixed order of local operations. While
forgetting, the partitions are restrictions of those already
obtained, so the same polynomial bound holds throughout a chain.

A chain is specified by its last call in the search tree, hence
there are polynomially many chains. At choices we take the cheapest
realization of each state over the possible chains. Every transition
uses polynomial time, including the recursive calls, since the
maximum pattern size decreases and the original $q$ is fixed.

Return the union of the deletions from a cheapest accepting computation
over all thresholds and radii, including the preliminary deletion.
By \cref{wh:invariant,wh:test} this is feasible. For the comparison of \cref{wh:sec4},
the heights are fixed before the threshold and radii. Write $R_i$
for the active vertices. Multiplying the bound of \cref{wh:lem4} by
$w_x$ and summing over $x\in Z^*\cap R$ shows that some enumerated
choice satisfies
\[
 w(Z^*\cap R_i)+\sum_z w(Z^*\cap D_z)
 \le (1+\gamma)w(Z^*\cap R).
\]
Only the sum over cells incurs the additional factor $1+\gamma$
of \cref{wh:cell}. The union of the deletions costs at most the sum
of the charges. Including both extra anchor deletions, we obtain
the bound
\[
 w(Z^*\setminus R)+(1+\gamma)^2 w(Z^*\cap R)+\delta\omega/2
 \le (1+\delta)\mathrm{OPT}+\delta\omega .
\]
This proves the residual guarantee. All costs are sums of polynomially
many input weights, and the residual updates have polynomial bit
complexity by \cref{km:lem52}. This closes the induction and proves
\cref{wh:the1}, hence \cref{km:the14}(i).

\section{Hardness when every forbidden graph is nonbipartite}\label{km:sec7}

Fix a finite nonempty family $\mathcal F$ of nonbipartite graphs.
The linear program in \cref{km:sec1-2} gives membership in APX.
We reduce from the APX-complete problem of vertex cover on cubic
graphs~\cite{AK00}. Write $\tau(G)$ for the minimum size of a vertex
cover of $G$. For an input graph $G_0$ we give an \emph{L-reduction}
with constants $\alpha,\beta>0$. This means that the optimum $z^*$
of the constructed instance satisfies $z^*\le\alpha\tau(G_0)$ and
that a deletion of size $z$ yields a cover of $G_0$ of size at most
$\tau(G_0)+\beta(z-z^*)$. Both transformations take polynomial time.

We first handle a single nonbipartite pattern that stays connected
after deletion of any one vertex. This case contains the entire geometric construction
for triangle hitting. The rest of the proof deals with patterns
that can be assembled from several parts of that construction.

\subsection{Representing the edges of the input graph}\label{km:sec7-1}

The empty input maps to the empty instance. Otherwise,
number the vertices of the cubic graph $G_0$ and let $m=|E(G_0)|$.
Replace each edge $e=ij$, $i<j$, by the path $i a_e b_e j$ to
obtain a graph $J$.

\begin{lemma}\label[lemma]{km:lem71}
We have $\tau(J)=m+\tau(G_0)\le 4\tau(G_0)$.
A cover of $J$ of size $c$ yields a cover of $G_0$ of size at
most $c-m$ in polynomial time.
\end{lemma}
\begin{proof}
Extend a cover of $G_0$ by choosing one internal vertex of each
path, adjacent to the omitted endpoint if there is one. Conversely,
a cover of $J$ uses at least one internal vertex of each path and
both if it omits both endpoints. Keep the original vertices in the
cover and add one endpoint of each uncovered edge of $G_0$. The
second internal vertex of each such path pays for this addition.
Finally, $m\le 3\tau(G_0)$ since every vertex covers three edges.
\end{proof}

We represent a supergraph of $J$, called the \emph{base}, by closed
segments. Draw one vertical segment at $x=10i$ for each original
vertex $i$. Assign the edges distinct horizontal rows ten units
apart and extend each vertical segment three units beyond the extreme
rows. In the row of $e=ij$, the segments for $a_e$ and $b_e$
have respective horizontal projections
\[
 [10i-1,10i+5]\qquad\text{and}\qquad[10i+5,10j+1].
\]
Call the intersections along $i a_e b_e j$ the \emph{designated
contacts}. A disk of radius $1/4$ about each designated contact
meets only its two segments, and the disks are pairwise disjoint.

A horizontal segment may also cross columns strictly between $i$
and $j$. After deleting a cover of $J$ at most one horizontal
segment remains in each row, since $a_e b_e$ is an edge. Thus
every remaining intersection is between a horizontal and a
vertical segment, and the surviving base is bipartite. Thickening each segment
by $1/100$ in both coordinates gives an axis-parallel rectangle
representation of the same base, with the same isolation property
at the designated contacts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line width=1pt]
 \foreach \xx/\lab in {0/i,4/t,8/j}
 \draw[inkblue] (\xx,-.67) -- (\xx,.67) node[above] {$\lab$};
 \draw[inkgreen,line width=1.6pt] (-.4,0) -- (2,0);
 \draw[inkgreen!40!black,line width=1.6pt] (2,0) -- (8.4,0);
 \node[above] at (1,0) {$a_e$};
 \node[above] at (5.8,0) {$b_e$};
 \foreach \xx in {0,2,8} {
 \draw[black!60,line width=.5pt] (\xx,0) circle (.34);
 \draw[red!65!black,line width=1.4pt] (\xx,0) +(-.16,-.21) -- +(.16,.21);
}
\end{tikzpicture}
\caption{A row for $e=ij$, with the three designated contacts circled.
For triangle hitting we add a short diagonal segment at each contact.
The crossing with column $t$ gives the extra edge $tb_e$.}
\label{km:fig12}
\end{figure}

A graph is \emph{2-connected} if it has at least three vertices
and remains connected after deleting any one vertex. The case of
a single such pattern explains the role of the designated contacts.

\begin{proposition}\label[proposition]{km:pro72}
For a single 2-connected nonbipartite graph $P$, hitting $P$ is
APX-hard on both segment and axis-parallel rectangle graphs, even
with a representation supplied.
\end{proposition}
\begin{proof}
Let $k=|V(P)|$. At each designated contact add $k-2$ short
segments of distinct slopes through the contact, all inside its disk,
or $k-2$ small squares of distinct sizes centered there. These new vertices are private to that edge
of $J$. Together with its endpoints they form a $k$-clique
containing $P$.

After deleting a cover of $J$, each such clique has at most $k-1$
vertices and shares at most one vertex with the rest of the graph.
Every 2-connected subgraph is therefore in the bipartite base or in
a single remaining clique. Neither contains $P$. Conversely, any
solution must hit each designated clique. Take the deleted base
vertices and, for each edge of $J$ still uncovered, replace a deleted
private vertex of that edge by an endpoint. The resulting cover costs
at most the solution size. Thus the optimum is $\tau(J)$, and
\cref{km:lem71} gives an L-reduction with constants $(4,1)$.
\end{proof}

\subsection{An order on connected patterns}\label{km:sec7-2}

A \emph{cut vertex} is a vertex whose deletion increases the number
of components. A \emph{bridge} is an edge with the same property.
A \emph{block} is a maximal 2-connected subgraph, a bridge with its
ends, or an isolated vertex. Distinct blocks share at most one
vertex, which must then be a cut vertex.

Why does \cref{km:pro72} need 2-connectivity? Suppose $P$ consists
of two triangles meeting at a vertex. Two different cliques, each
too small to contain $P$, may still contain one triangle each and
share a vertex. Our construction represents just one nonbipartite
block of $P$ at a designated contact. To choose this block we
compare the sizes and relative positions of the nonbipartite blocks.

For a connected graph $Q$, form $Q^+$ by making each nonbipartite
block a clique and each bipartite block complete bipartite on its
given sides. Adding edges within a block cannot bypass a cut vertex, so this
leaves the vertex sets of the blocks unchanged
and preserves which blocks are bipartite.

For a graph $M$, write $\widehat M$ for the graph obtained by
making \emph{all} blocks cliques. Measure the distance between two
blocks of $M$ by the minimum distance between their vertices in
$\widehat M$. In particular, blocks sharing a vertex have distance
zero, and blocks in distinct components have infinite distance.
We have $\widehat{Q^+}=\widehat Q$. Also, an embedding of $M$
as a subgraph of $L$ gives an embedding of $\widehat M$ in
$\widehat L$, since the vertices of each block map into one
block. Hence distances between vertex sets in the completed graphs
cannot increase under an embedding.

\begin{definition}[Signature]\label[definition]{km:def73}
For a connected nonbipartite graph $P$, let $k$ be the largest
number of vertices in a nonbipartite block. The first entry of the
signature is $k$. Mark all nonbipartite blocks of order $k$.
Initially each marked block forms a cluster of its own.
The distance between clusters is the minimum distance between a block
in one and a block in the other.

While more than one cluster remains, let $d$ be the least distance
between distinct clusters. Form an auxiliary graph on the clusters,
joining pairs at distance $d$. Let $s$ be the largest number of
clusters in a connected component of this graph. Append $(-d,s)$
to the signature. Merge each component of size $s$ into one cluster
and discard the smaller components.
\end{definition}

Each round has $s\ge 2$, so we finish with one cluster. Order the
signatures lexicographically, with a proper prefix preceding its
extensions. Thus at the first different round a smaller distance
gives a larger signature, and for equal distances a larger component
gives a larger signature. Place all bipartite graphs first.
The reason for keeping only the largest components is that an
injection from one such component into another of the same size
must use every cluster of the latter.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.9pt]
 \draw[inkgreen,line width=1.4pt] (2,0)--(3.5,0) (5.5,0)--(7,0);
 \foreach \xx in {0,3.5,7}{
 \begin{scope}[xshift=\xx cm]
 \draw[inkblue,fill=inkblue!9]
 (0,0)--(.5,.72)--(1,0)--cycle (1,0)--(1.5,.72)--(2,0)--cycle;
 \foreach \x/\y in {0/0,.5/.72,1/0,1.5/.72,2/0}
 \fill[inkblue] (\x,\y) circle (1.7pt);
 \draw[black!70,line width=.6pt] (0,-.16)--(0,-.30)--(2,-.30)--(2,-.16);
 \end{scope}
}
\end{tikzpicture}
\caption{The six triangles first form three pairs at distance zero.
The two bridges then join the three pairs at distance one.
The signature is $(3,(0,2),(-1,3))$. Attaching a seventh triangle
by a bridge leaves the signature unchanged, since the first round
discards that triangle.}\label{km:fig13}
\end{figure}

\subsection{Attaching a connected pattern}\label{km:sec7-3}

Fix a connected nonbipartite graph $P$. Choose a marked block $B$
in its final cluster and put $k=|V(B)|$. Thus $B$ survives every
round of the signature construction. Remove from $P^+$ the edges of the
clique on $V(B)$. Each resulting component contains precisely
one vertex of $B$, since a path outside $B$ between two of its
vertices would enlarge the block. Call the component containing
$a\in V(B)$ the \emph{arm} $R_a$, rooted at $a$. It may
consist of $a$ alone.

Choose two distinct vertices $u,v$ of $B$. Construct $G(P)$
from the base as follows.
\begin{enumerate}
\item At each base vertex $x$, attach one copy each of $R_u$
and $R_v$ by identifying their roots with $x$.
\item For each edge $xy$ of $J$, add $k-2$ private vertices
forming a clique with $x,y$. Index them by
$a\in V(B)\setminus\{u,v\}$ and attach $R_a$ at the vertex
indexed by $a$.
\end{enumerate}
All copies are otherwise disjoint. Each edge $xy$ of $J$ now
supports a copy of $P^+$, using $R_u$ at $x$ and $R_v$
at $y$. A matching in $J$ gives vertex-disjoint copies.
All edges at $x$ share its two arms. This
sharing matters. If $P$ consists of two triangles meeting at $u$,
putting a fresh copy of $R_u$ at $x$ for each incident edge could
leave two triangles meeting at $x$ even after deleting all its
neighbors in $J$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line width=.95pt]
\foreach \xx in {0,6.2}{
 \begin{scope}[xshift=\xx cm]
 \draw[inkblue,fill=inkblue!10] (-1,0)--(1,0)--(0,1.05)--cycle;
 \draw[red!65!black] (0,1.05)--(-.52,1.85)--(.52,1.85)--cycle;
 \draw[inkgreen] (-1,0)--(-2,0)--(-1.5,.78)--cycle;
 \foreach \x/\y in {-2/0,-1.5/.78,-.52/1.85,.52/1.85}
 \fill (\x,\y) circle (1.7pt);
 \foreach \x/\y in {-1/0,1/0,0/1.05}
 \fill[inkblue] (\x,\y) circle (2.1pt);
 \end{scope}
}
\draw[inkgreen] (1,0)--(2,0);
\fill (2,0) circle (1.7pt);
\node[below] at (-1,0) {$u$};
\node[below] at (1,0) {$v$};
\node[left] at (-.1,1.05) {$a$};
\node at (0,.33) {$B$};
\begin{scope}[xshift=6.2cm]
 \draw[inkgreen] (1,0)--(2,0)--(1.5,.78)--cycle;
 \foreach \x/\y in {2/0,1.5/.78} \fill (\x,\y) circle (1.7pt);
 \foreach \x in {-1,1}{
 \draw[inkgreen] (\x,0)--(\x,-.62);
 \fill (\x,-.62) circle (1.7pt);
}
 \node[below right] at (-1,0) {$x$};
 \node[below left] at (1,0) {$y$};
 \node[left] at (-.1,1.05) {$a$};
\end{scope}
\node at (0,-1.07) {(a) Pattern $P$};
\node at (6.2,-1.07) {(b) Attachment at $xy$};
\end{tikzpicture}
\caption{The shaded block $B$ belongs to the final cluster.
Each base vertex receives both the triangle $R_u$ and the edge
$R_v$. Only the vertex indexed by $a$ and its arm $R_a$
are private to $xy$.}\label{km:fig14}
\end{figure}

\begin{lemma}\label[lemma]{km:lem74}
Both $G(P)$ and $Q^+$, for any connected $Q$, have segment
representations and axis-parallel rectangle representations.
For fixed $P,Q$ these can be constructed in polynomial time with
rational coordinates.
\end{lemma}
\begin{proof}
At a designated contact, draw $k-2$ short segments through the
contact inside its disk, with pairwise distinct slopes different
from those of the two base segments. Each segment now has an open
interval free of other objects. To attach a clique at an existing
segment, draw short segments of distinct new slopes through a point
in such an interval. For a complete bipartite block, draw the other
members of the root's side parallel to the root, then draw disjoint
perpendicular segments crossing the root and all its parallels.
These drawings fit in an arbitrarily small neighborhood and give
every new segment a free interval.

For rectangles use the thickened base. Relative to each contact,
give all private rectangles lower left corner $(-1/25,-1/25)$
and choose their upper right corners in $(1/25,1/12)^2$, with
first coordinate strictly increasing and second coordinate strictly
decreasing. These rectangles lie in the disk and contain the contact.
Their upper right corners lie outside both base rectangles and outside
every other private rectangle. Each thus has an exposed side interval.
The base rectangles also have exposed intervals between contacts or
beyond the extreme rows.

To attach a clique at a rectangle, center a scaled copy of this
construction at an exposed side point, orienting the upper right
corners outwards. For a complete bipartite block, put the other
members of the root's side in disjoint parallel strips just outside
the chosen side. Draw disjoint perpendicular strips crossing them and
extending slightly into the root. Extending the strips past their
crossings leaves each one an exposed side interval.

In both representations we can therefore attach blocks successively
outwards from each root, using disjoint neighborhoods for siblings.
Starting from a single object gives $Q^+$ by the same construction.
Use rational direction vectors and their perpendiculars for the
segments. The horizontal base segments have spare intervals at offsets
$(2,3)$ and $(7,8)$, respectively, from $10i$, and the columns
have space above all rows. Thus all local drawings can use fixed
rational coordinates before translation, since their sizes and depths
depend only on $P,Q$.
\end{proof}

\subsection{Which patterns can survive a cover?}\label{km:sec7-4}

Deleting a cover of $J$ breaks every designated clique. Other
marked cliques may survive in the arms. We show that they cannot
assemble into a pattern with signature as large as that of $P$.

\begin{lemma}\label[lemma]{km:lem75}
Let $L$ be obtained from $G(P)$ by deleting a vertex cover of
$J$. Every connected nonbipartite subgraph of $L$ has strictly
smaller signature than $P$.
\end{lemma}
\begin{proof}
The surviving base is bipartite. Each designated clique has at most
$k-1$ vertices left and meets the surviving base in at most one
vertex. Each arm attaches only at its root, and deleting a root
cannot enlarge a block or create an odd cycle. Thus every nonbipartite
block of $L$ has at most $k$ vertices, with equality precisely
for the intact marked cliques in the arms.

Label each such clique by the marked block $M$ of $P$ from which
it came. Group the cliques by the root of their arm, keeping the
group even if that root was deleted. A private vertex carries just
one arm and a base vertex carries $R_u$ and $R_v$. Consequently
the labels in each group are distinct and none is $B$.

Write $\rho(M)$ for the distance of $M$ from $B$ in
$\widehat P$, equivalently its distance from the root of its arm.
Two cliques in the same arm have distance in $\widehat L$ at
least that of their labels in $\widehat P$. Indeed, a path leaving
the arm must reenter at the same root, and completing blocks cannot
bypass a cut vertex. For cliques in different arms with roots $x,y$
and labels $M,N$, the distance is at least
\[
 \rho(M)+\rho(N)+\mathbf 1_{\{x\ne y\}} .
\]
A path must reach both roots, and if a required root is missing
there is no path.

Suppose $P'$ embeds in $L$ and has signature at least that
of $P$. Its first entry must be $k$. Each marked block of $P'$
is 2-connected and nonbipartite, so its image occupies all vertices
of an intact marked clique. Distinct marked blocks occupy distinct
cliques by injectivity.

We prove by induction that, after every common prefix of rounds,
each current cluster of $P'$ satisfies both properties below.
\begin{enumerate}[label=(\roman*)]
\item Its blocks occupy cliques in a single group.
\item Their labels form an entire current cluster of $P$ that
does not contain $B$.
\end{enumerate}
Initially the clusters are singletons and no label is $B$. Within
a group, distinct clusters of $P'$ correspond to distinct clusters
of $P$ because labels do not repeat there.

If $P$ has a single cluster
left, the invariant is impossible, since that cluster contains $B$.
Otherwise let $(-d,s)$ be the next pair for $P$. The signature
of $P'$ must have a next pair $(-d',s')$, since a proper prefix
would be smaller. Every label $M$ used by a current cluster of
$P'$ satisfies $\rho(M)\ge d$. Indeed, its cluster in $P$
differs from the one containing $B$, which survives every round.

The distance between the images of two distinct current clusters
of $P'$ is at least $2d+1$ across groups. Within a group, the
lower bound is $d$ in one arm and $2d$ in different arms.
Since an embedding cannot increase distances after block completion,
$d'\ge d$. The signature order forces $d'=d$.

Consider an edge of the auxiliary graph of $P'$. Its endpoints
must use a single group. Take blocks witnessing their distance $d$.
If their images are in one arm, the corresponding clusters in $P$
are at distance $d$ and hence adjacent. If the images are in
different arms, then $2d\le d$, so $d=0$. Both labels then have
distance zero to $B$, and both clusters are adjacent to the
cluster of $B$. In either case they lie in one auxiliary component
of $P$.

Thus each auxiliary component of $P'$ maps injectively into a
single auxiliary component of $P$, all within one group.
Consequently $s'\le s$, and the signature order gives $s'=s$.
Each retained component of $P'$ therefore fills an entire component
of $P$, which necessarily avoids the cluster of $B$. Merging
preserves the invariant. This extends the common prefix by one
round and eventually gives the contradiction at the final cluster.
\end{proof}

The reverse direction uses only the way the arms are shared.

\begin{lemma}\label[lemma]{hard:select}
Given $Z\subseteq V(G(P))$, we can select at most $|Z|$ vertices
of $J$ in polynomial time so that every matching of edges left
uncovered yields as many vertex-disjoint copies of $P^+$ in
$G(P)-Z$.
\end{lemma}
\begin{proof}
For a deletion at a base vertex or in one of its arms, select that
base vertex. For a deletion at a private vertex or in its arm, select
one endpoint of its edge in $J$. For any uncovered edge, both base
vertices, its private vertices and all their arms are intact. The
copy of $P^+$ they support is disjoint from the copies for edges
with no endpoint in common.
\end{proof}

\subsection{Disconnected patterns and finite families}\label{km:sec7-5}

\begin{proof}[Proof of \cref{km:the14}(ii)]
List the distinct connected components of the members of $\mathcal F$,
up to isomorphism, as $Q_1,\ldots,Q_p$ in increasing signature
order, breaking ties arbitrarily. Take the least index $t$ for
which some $F\in\mathcal F$ satisfies
\[
 \text{each component of $F$ is a subgraph of some $Q_i^+$
 with $i\le t$.}
\]
Such an index exists since each $Q_i$ embeds in $Q_i^+$.
The graph $P=Q_t$ must be nonbipartite because each $F$ has
a nonbipartite component.

Fix a witnessing $F$ and choose a separate copy of a suitable
$Q_i^+$ for each component. Their disjoint union is
$T\uplus bP^+$, where $T$ uses only indices below $t$ and
$b\ge 1$ by minimality. It contains $F$. Conversely, no disjoint
union of completions with indices below $t$, even with repetitions,
contains any member of $\mathcal F$.

We need $b$ disjoint copies of $P^+$ to complete $F$ in the
presence of an intact $T$. A matching of fewer than $b$ edges
has at most $2b-2$ endpoints. To absorb this additive cost by
averaging, set $a=2b-1$. With $N=|V(J)|$, construct $a$ disjoint
copies of $G(P)$ and $aN+1$ disjoint copies of $T$. The graphs $P,T$ and the integers $a,b$ depend only on
$\mathcal F$. By \cref{km:lem74} the copies can be drawn in
disjoint regions in either representation.

Delete a minimum cover of $J$ in each copy of $G(P)$. If a
forbidden copy remained, each of its components in a copy of $G(P)$
would have type $Q_i$ with $i<t$, by \cref{km:lem75} and the
ordering of bipartite graphs. Such a component embeds in $Q_i^+$.
Each component in a copy of $T$ already lies in some $Q_i^+$
with $i<t$. This contradicts minimality of $t$. Hence the optimum
satisfies $z^*\le a\tau(J)\le 4a\tau(G_0)$.

Given a feasible deletion of size $z>aN$, replace it by all
$aN$ base vertices, which suffice by the same argument. We now
have a deletion of size at most $z$ leaving an intact copy of $T$
when $T$ is nonempty. Apply \cref{hard:select}
in each copy of $G(P)$, choosing at most $z$ base vertices in
total. A matching of $b$ uncovered edges across the copies of $J$
would give $b$ disjoint intact copies of $P^+$. Together with $T$
they would contain $F$, since extra edges can be ignored. Thus
adding both endpoints of a maximal matching of uncovered edges
completes all the covers at a total extra cost of at most
$2(b-1)=a-1$.

The smallest resulting cover of $J$ has size at most
\[
 \left\lfloor \frac{z+a-1}{a}\right\rfloor
 =\left\lceil\frac{z}{a}\right\rceil
 \le \tau(J)+\left\lceil\frac{z-z^*}{a}\right\rceil
 \le \tau(J)+z-z^*,
\]
where the last inequality uses integrality. By \cref{km:lem71}
this gives a cover of $G_0$ of size at most $\tau(G_0)+z-z^*$.
The L-reduction has constants $(4a,1)$.
\end{proof}

\clearpage
\section{Open problems}\label{sec:open}
There are several interesting open problems.

Does minimum-weight vertex cover on string graphs admit an efficient
polynomial-time approximation scheme (EPTAS)? We seek a
$(1+\varepsilon)$-approximation in time $f(1/\varepsilon)N^{O(1)}$,
where $N$ is the input length and the exponent is independent of
$\varepsilon$. Even the unit-weight case is open. More generally,
can one obtain an EPTAS on graphs excluding any fixed induced minor?

Can we extend our results to bounded treewidth, i.e., for every fixed nonempty minor-closed class $\mathcal P$
of bounded treewidth, does minimum-weight vertex deletion to
$\mathcal P$ admit a PTAS on graphs excluding a fixed induced minor?

Does maximum-weight independent set admit a PTAS on string graphs,
or more generally on graphs excluding any fixed induced minor?
The additive loss of $\varepsilon w(V(G))$ in \cref{km:lem42}
can exceed the optimum. Even with unit weights, a clique on $n$
vertices has no independent set larger than one, while the allowed loss is
$\varepsilon n$. A polynomial-time constant-factor approximation
on string graphs would already be a significant step.

\appendix
\section{Constructing the deletion list}\label{km:appA}

We prove \cref{km:lem37}. Fix a dense configuration as in
\cref{km:def36}, with $\kappa$ to be chosen below. Write $X=C_{\mathrm{high}}$ and $r=|X|\ge h$.
For the analysis fix an admissible $S$ and an orientation witnessing
admissibility. Call a copy \emph{protected} if it belongs to $C(S)$.
The first option is $(X,1)$. If it fails, more than $\eta r$ copies
in $X$ are protected.

The neighborhood of any such copy would be a good option by
\eqref{km:protectednb} for small enough $\kappa$. But at price one
we can list only a constant number of options. We combine large
pieces of neighborhoods with little overlap, so their union pays
for a longer description. If few protected copies have such pieces,
we will instead count how often each copy occurs in small pieces
and offer batches of copies with similar counts. We construct
both lists without knowing $S$, fixing all tie-breaking orders in advance.

\subsection{Rows and columns}\label{km:secA-1}

Order the current copies, keeping the copies of each item consecutive.
For $x\in X$, let $R_x$ be the longest prefix of the ordered
neighborhood of $x$ that has size at most $h$ and includes only
whole groups of copies. View $R_x$ as a row of a zero--one matrix,
with a column $T_y=\{x\in X:y\in R_x\}$ for each current copy $y$.
Copies of the same item have identical columns and, if in $X$,
identical rows. Count identical rows and columns with their
multiplicities. Throughout the appendix, an \emph{entry} means a one
in this matrix.

Set
\[
 \lambda=\frac{\eta^2}{100(d+1)},\qquad
 \kappa=\lambda^3,\qquad \rho=\lambda^9.
\]
Since $\deg_{\widehat J}(x)\ge h$, the deficit $h-|R_x|$ is zero or
less than the size of the next group of copies. Thus (D2) gives
$(1-\kappa)h\le |R_x|\le h$. If $x$ is protected, \eqref{km:protectednb} gives
\begin{equation}\label{km:rowbound}
 |R_x\cap C(S)|\le d\kappa(1+\eta^{-2})h\le\lambda^2h.
\end{equation}
Our aim is to exploit this estimate without listing all the rows.

\begin{lemma}\label[lemma]{km:representatives}
Restrict any subfamily of rows to $M$ columns or any subfamily of
columns to $M$ rows. For $0<\mu\le1/2$ we can select
$(1/\mu)^{O(1)}$ representatives from the restricted family in
polynomial time so that each set differs from its representative
in at most $\mu M$ elements.
\end{lemma}

\begin{proof}
On any $m$ columns the rows have at most $(m+1)^a$ distinct traces,
where $a=c_{\mathrm{vc}}+1$. Indeed, intersect a neighborhood trace
from (D1) with one of $m+1$ prefixes. The same bound holds for
columns on $m$ rows. As we scan the columns, the set of rows whose
prefix has not ended changes at most $m$ times, and we intersect
that set with a neighborhood trace.

Greedily select a maximal subfamily with all pairwise symmetric
differences larger than $\mu M$. Maximality gives the error bound.
If the subfamily has size $j\ge2$, sample $\lceil3\ln(2j)/\mu\rceil$
points of the ground set independently and uniformly. The probability
of missing any fixed difference is at most $(2j)^{-3}$. Hence some
sample distinguishes all pairs. The trace bound gives
\[
 j\le(3\ln(2j)/\mu+2)^a=O(j^{1/2}\mu^{-a}),
\]
where we used $\ln(2j)=O(j^{1/(2a)})$ for fixed $a$.
Thus $j=O(\mu^{-2a})$. Only the bound uses sampling.
\end{proof}

\subsection{Frequency bands}\label{km:secA-2}

The \emph{frequency} of a column $y$ is $|T_y|/r$. We group
columns by frequency and assign each group, called a \emph{band},
a price. An option at price $s$ must contain $\Omega(sh)$ copies
and we may spend $O(s)$ bits to describe it.

Two estimates explain the choice of prices. First, among columns
of frequency at most $s^{-2}$, any $O(sh)$ columns account for
only $O(rh/s)$ entries. This limits both the overlap when combining
pieces of rows and the cost of ignoring one batch of columns per band.

Second, the counts used to rank columns will depend on choices made
in earlier bands. Suppose the prices grow from $s$ to $s^p$ at
each step, for a fixed integer $p>1$. A band of frequencies in
$(s^{-2p},s^{-2}]$ has at most $hs^{2p}$ columns, since the frequencies
sum to $\sum_x |R_x|/r\le h$. If we miss $O(r/s^{2p+1})$
rows per protected column, we lose only $O(rh/s)$ entries in all.
Thus we can stop selecting protected columns once none covers more
than a constant times $r/s^{2p+1}$ new rows.
This takes $O(s^{2p+1})$ columns, each described to sufficient
accuracy in $O(\log s)$ bits by \cref{km:representatives}.

We need this description only at a later price. By treating even
and odd bands separately we can wait until price $s^{p^2}$.
One parity still contains at least half the entries of interest.
Taking $p=3$ gives $p^2>2p+1$, so the next price of the same
parity pays for the description.

Accordingly let $s_0=2$ and $s_{i+1}=s_i^3$. Ignore zero frequencies.
Put columns of frequency greater than $s_0^{-6}$ in $B_0$, and
those of frequency in $(s_i^{-6},s_i^{-2}]$ in $B_i$ for $i\ge1$.
These intervals are consecutive. We have $\sum_i1/s_i\le1$ and
\begin{equation}\label{km:eq17}
 |B_i|\le hs_i^6,\qquad |T_y|\le 4r/s_i^2
 \quad\text{for } y\in\bigcup_{j\ge i}B_j.
\end{equation}
The factor four covers $i=0$.

In a band with many columns, a single item supplying many
identical rows could distort their counts. We therefore stop
splitting an item's rows once their multiplicity becomes too
large, keeping the rest of each such row together. Set
\[
 \gamma_i=\lambda/s_i^7,\qquad
 \sigma_i=\frac{\lambda\gamma_i}{(d+1)s_i}.
\]
For each item $u$ supplying rows let $t(u)$ be the first $i$ with
$|C(u)|>\sigma_i r$. For $x\in C(u)$ put
\[
 P_i(x)=
 \begin{cases}
 R_x\cap B_i & i<t(u),\\
 R_x\cap\bigcup_{j\ge i}B_j & i=t(u),\\
 \varnothing & i>t(u).
 \end{cases}
\]
The part at $t(u)$ is the \emph{final part}. Fewer than $1/\sigma_i$
items stop at $i$ because their sets $C(u)$ are disjoint subsets of $X$.
Each item continuing past $i$ supplies at most $\sigma_i r$ rows.

A part of size at least $\lambda h$ is \emph{large}. A smaller part
before the final part is \emph{light}. Small final parts have at most
$\lambda rh$ entries in total, since each row has only one final part.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.47cm,y=.59cm,font=\small]
\foreach \lo/\hi/\idx in {0/5/0,5/10/1,10/15/2,15/20/3}{
 \node at ({(\lo+\hi)/2},2.5){band $\idx$};
 \draw[black!50] (\lo,0) rectangle (\hi,2);
}
\draw[black!50] (0,1)--(20,1);
\node[left] at (0,1.5){$x$};
\node[left] at (0,.5){$x'$};
\foreach \idx in {2,6,10,11,12,14,18}{
 \fill[inkblue!80] (\idx+.10,1.1) rectangle (\idx+.9,1.9);
}
\foreach \idx in {1,3,5,9,12,16,17}{
 \fill[inkgreen!85] (\idx+.10,.1) rectangle (\idx+.9,.9);
}
\draw[inkgreen,thick] (5,-.2)--(5,-.45)--(20,-.45)--(20,-.2);
\node[below,text=inkgreen] at (12.5,-.45){final part of $x'$};
\end{tikzpicture}
\caption{Two rows after ordering columns by band. Filled squares indicate incidences.
The first row is divided at every band boundary shown. The item supplying
the second row stops at band 1, so all its entries from that band onward
form a single part.}
\label{km:fig15}
\end{figure}

\subsection{Unions of large parts}\label{km:secA-3}

For each $i$ let $X_i$ consist of the rows with a large part at $i$.
We want to combine large parts of protected rows into a good option
of price $s_i$. A lower bound on the size of the union will both
justify its price and control the fraction of protected columns.

\begin{lemma}\label[lemma]{km:lemA5}
We can list unions of large parts, at price $s_i$ for band $i$,
so that either some union is good or at most $2\lambda r$ large
parts in total belong to protected rows.
\end{lemma}

\begin{proof}
Skip indices with $|X_i|<\lambda r/s_i$. Fix any other index.
Group the rows in $X_i$ so that the parts in each group differ
from a representative part by at most $\lambda^2h$ elements.
For final parts group by item, using fewer than $1/\sigma_i$ groups
with zero error even though the parts can extend past $B_i$.
For the others apply \cref{km:representatives} to the large parts
on $B_i$ with $\mu=\lambda^2/s_i^6$. Group the rows by their
representative.
By \eqref{km:eq17} the required error holds, and altogether we use
$s_i^{O(1)}$ groups.

A group may contain far more rows than another. To count protected
rows we take equal numbers from the chosen groups in each iteration.
Initially all rows in $X_i$ are unused. While at least
$\lambda^2|X_i|/2$ are unused, do the following.
\begin{enumerate}
\item Choose $k=\lceil\lambda^5s_i\rceil$ groups successively,
each containing an unused row, so that each representative adds
at least $\lambda h/2$ new columns to the union.
\item For each subcollection of at least $\lambda^2 k/2$ chosen groups,
list the union of their representatives at price $s_i$.
\item Let $m$ be the smallest number of unused rows in a chosen
group. Mark $m$ unused rows in each chosen group as used.
\end{enumerate}
Each iteration exhausts at least one group. A group is chosen at
most once within an iteration, since its representative cannot add
new columns twice. Any subcollection still
adds at least $\lambda h/2$ columns per group in the chosen order.
Hence each listed union has size at least
$\lambda^2 k\lambda h/4\ge\rho s_i h$.

To justify Step 1, let $Y$ be the union so far. Before each choice
$|Y|<\lambda^5s_i h$, and every column of $Y$ is in band $i$ or later.
By \eqref{km:eq17}, the average overlap of an unused part with $Y$
is at most
\[
 \frac{|Y|\cdot 4r/s_i^2}{\lambda^2 |X_i|/2}
 \le 8\lambda^2h.
\]
Some unused row therefore has a representative meeting $Y$ in at most
$9\lambda^2h\le\lambda h/2$ columns. The representative itself is large,
so adds at least $\lambda h/2$ columns. We find such a group by a scan.

If at least $\lambda^2|X_i|$ rows of $X_i$ are protected, at least half of
these are used by termination. Thus in some iteration at least a
$\lambda^2/2$ fraction of the newly used rows are protected.
Equal numbers per group ensure that at least $\lambda^2 k/2$
groups contribute a protected row. Take precisely these groups in
Step 2. Each of their representatives contains at most $2\lambda^2h$
protected columns by \eqref{km:rowbound} and the approximation error.
The union is good since $2\lambda^2 h/(\lambda h/2)=4\lambda\le\eta$.

Thus if no union is good, skipped and processed indices together give
at most
\[
 \sum_i \lambda r/s_i+\lambda^2\sum_i |X_i|\le 2\lambda r
\]
large parts of protected rows. Here each row has at most $1/\lambda$
large parts.
\end{proof}

\subsection{Ranking columns in light parts}\label{km:secA-4}

Suppose no previous option is good. The protected rows have at least
$\eta(1-\kappa)rh$ entries. By \cref{km:lemA5}, after omitting large
parts and small final parts, at least
$(\eta(1-\kappa)-3\lambda)rh\ge 2\eta rh/3$ remain. Thus for one
parity of $i$ at least $\eta rh/3$ entries of protected rows lie in
light parts of that parity.

Try both parities. Within one parity process the bands in increasing
order. For $y\in B_i$ let
\[
 L_y=\{x\in T_y:P_i(x)\text{ is light}\}.
\]
A protected column can have large $|L_y|$ because of its occurrences
in unprotected rows. We limit this effect by guessing, in each band,
a set of rows that meet protected columns. Give each such row one
mark. A row \emph{retires} after $d+1$ marks and contributes no
further score. Why should protected rows rarely retire? A protected
row correctly marked in $d+1$ bands meets $d+1$ distinct protected
items, since copies of one item have the same frequency. At least one
adjacency must point into the row's item. Each chosen protected
column comes from an item with at most $d$ outneighbors, each
supplying at most $\sigma_i r$ rows with light parts at $i$.

For each band $i$ use \cref{km:representatives} to choose
$s_i^{O(1)}$ representatives for the sets $L_y$, with error at
most $\sigma_i r$. Indeed, these sets are columns restricted to
the rows with a light part at $i$, of which there are at most $r$.
Use $\mu=\sigma_i$ on this common set of rows.
An \emph{update} is a union of at most $\lfloor1/\gamma_i\rfloor$
representatives, possibly empty. It gives one mark to each row
in the union, regardless of overlaps.

For band $i$ enumerate all choices of one update for each earlier
band of the same parity. Starting from zero marks, apply these updates
and score each $y\in B_i$ by the number of rows in $L_y$ with at most
$d$ marks. Thus a row still scores in the band in which it retires.
Sort the columns by decreasing score, breaking ties by a fixed order. Divide this order into batches of
$\lceil\lambda s_i h\rceil$ consecutive columns and list each full
batch at price $s_i$. Each has size at least $\rho s_i h$.

\begin{lemma}\label[lemma]{km:lemA10}
If the first option and all unions of large parts fail, some listed
batch is good.
\end{lemma}

\begin{proof}
Use the parity with at least $\eta rh/3$ entries of protected rows
in light parts. We specify updates through the last nonempty band of this
parity. The full list includes the batches obtained from every
prefix of this sequence. Let $\Sigma$ be the resulting
total score over this parity, and $\Sigma_S$ the score of its
protected columns. We bound $\Sigma$ from below using protected
\emph{rows}, then $\Sigma_S$ from above using protected \emph{columns}.

In band $i$ start with $D_i=\emptyset$. As long as some protected
$y\in B_i$ satisfies $|L_y\setminus D_i|>\gamma_i r$, add $L_y$ to
$D_i$ by union. Each addition covers more than $\gamma_i r$ new
rows out of $r$, so there are at most $\lfloor1/\gamma_i\rfloor$
additions. Replacing the chosen sets by their representatives
gives an allowed update $M_i$. Summing the approximation errors
and using the stopping condition gives
\begin{equation}\label{km:eq22}
 |D_i\triangle M_i|\le\sigma_i r/\gamma_i,\qquad
 |L_y\setminus D_i|\le\gamma_i r
 \quad\text{for every protected $y\in B_i$}.
\end{equation}

Consider a protected row of item $u$ marked in band $i$. Unless it
lies in $M_i\setminus D_i$, it meets a chosen protected column of
some item $v$. Choose one such $v$ for this mark.
If $u\to v$, charge the mark to $v$.
For a fixed row this happens at most $d$ times, since each outneighbor
supplies columns in a single band. If $v\to u$, the item $u$ is one
of at most $d$ outneighbors of $v$, each supplying at most $\sigma_i r$
rows with light parts at $i$. There are at most $1/\gamma_i$ chosen columns.
Including the errors in \eqref{km:eq22}, at most
\[
 \sigma_i r/\gamma_i+d\sigma_i r/\gamma_i=\lambda r/s_i
\]
protected rows receive an uncharged mark in this band. Retirement
requires an uncharged mark. Since $\sum_i1/s_i\le1$, at most
$\lambda r$ protected rows ever retire. Each loses at most $h$
entries across all bands, so $\Sigma\ge(\eta/3-\lambda)rh$.

Now count the score of protected columns. In each band in which a
row is marked while still contributing, it contributes less than
$\lambda h$, the size bound for a light part. Each row has at most
$d+1$ such bands. In band $i$ the remaining contributions come from
rows outside $M_i$. Those in $D_i\setminus M_i$ contribute at most
$h\sigma_i r/\gamma_i$ in total. Outside $D_i$ each protected column
receives at most $\gamma_i r$ by \eqref{km:eq22}. Therefore
\[
 \Sigma_S\le (d+1)\lambda rh+
 \sum_i \bigl(h\sigma_i r/\gamma_i+|B_i|\gamma_i r\bigr)
 \le (d+3)\lambda rh,
\]
using \eqref{km:eq17} and $\sum_i 1/s_i\le1$.

Suppose every full batch fails. More than an $\eta$ fraction of its
columns are then protected, and each scores at least as much as every
column of the next batch in the band. Thus the protected score of each
full batch is at least $\eta$ times the total score of the next batch,
even if that batch is incomplete. We miss only the first batch of
each nonempty band, which may itself be incomplete. Its score is at most
$\lceil\lambda s_i h\rceil\,4r/s_i^2\le8\lambda rh/s_i$
by \eqref{km:eq17}, since $\lambda h\ge\kappa h\ge1$ by (D2).
Thus the first batches together score at most $8\lambda rh$.
It follows that
\[
 \Sigma_S\ge\eta(\Sigma-8\lambda rh)
 \ge \eta(\eta/3-9\lambda)rh>(d+3)\lambda rh,
\]
a contradiction.
\end{proof}

\subsection{List size and running time}\label{km:secA-6}

\begin{proof}[Proof of \cref{km:lem37}]
The first option, the unions and the batches suffice by
\cref{km:lemA5,km:lemA10}. At price $s_i$, the large parts give at most $s_i^{O(1)}$
iterations, each listing at most $2^{\lceil\lambda^5s_i\rceil}$ unions.
For the light parts an update at $j$ names at most
$1/\gamma_j=s_j^7/\lambda$ representatives from $s_j^{O(1)}$
possibilities, using $O(s_j^7\log s_j)$ bits. All earlier updates of the same parity together
take $O(\sum_{j\le i-2}s_j^8)=O(s_i^{8/9})$ bits. Each choice gives
at most $|B_i|/(\lambda s_i h)\le s_i^5/\lambda$ full batches. This
bounds the number of options at price $s_i$ by $2^{O(s_i)}$.

For a budget $b$, compute all frequencies and visit the indices with
$s_i\le\min\{b,2\sqrt r\}$. Beyond this range either the price exceeds
$b$ or all remaining bands are empty by \eqref{km:eq17}. Even in an
empty band a final part may start, so test stopping indices at every
visited price and read any required suffix directly from the frequencies.
All groups and representatives are constructed in polynomial time.
Enumerating subcollections and updates, including trials yielding no
option, takes $2^{O(s_i)}n^{O(1)}$ time at each price. Summing gives
$2^{O(b)}n^{O(1)}$, as required.
\end{proof}

\section*{AI Disclosure}
The authors posed the questions, suggested directions and guided
the development of the results. GPT Astra 6.3 generated almost all
of the mathematical ideas and proofs. GPT Astra and Claude Fable
assisted with exposition and proof checking. The authors also used
ChatGPT to restructure the paper, simplify arguments, check proofs
and prepare figures.

\bibliographystyle{plain}
\bibliography{String_Graphs_hexagon}
\end{document}